\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Second Numerical Index of Hilbert-Valued Sequence, Function, Bochner, and Dual Measure Spaces},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B04, 46B20, 47A12, 46E40},
  pdfkeywords={second numerical index, numerical radius, skew-hermitian operators, vector-valued function spaces, Bochner spaces, extremally disconnected spaces, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\R}{{\mathbb{R}}}
\newcommand{\C}{{\mathbb{C}}}
\newcommand{\N}{{\mathbb{N}}}
\newcommand{\Lop}{{\mathcal{L}}}
\newcommand{\Lskew}{{\mathcal{L}_{\mathrm{skew}}}}
\newcommand{\np}{n'}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\qn}[2]{\nrm{#1 + Z(#2)}}
\newcommand{\cc}{{\mathsf{c}}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{breach_dec_4}{0.4757}{%
  \ifstrequal{#1}{c_hi_4}{0.8417}{%
  \ifstrequal{#1}{c_lo_4}{0.8416}{%
  \ifstrequal{#1}{exact_checks}{54{,}009}{%
  \ifstrequal{#1}{gap_lower_4}{0.3416}{%
  \ifstrequal{#1}{mutants_caught}{14}{%
  \ifstrequal{#1}{pos_dec_4}{0.2335}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{exact_checks}{fifty-four thousand nine}{%
  \ifstrequal{#1}{mutants_caught}{fourteen}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\title[Second numerical index of Hilbert-valued function...]{Second Numerical Index of Hilbert-Valued Sequence, Function, Bochner, and Dual Measure Spaces}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 20, 2026}
\subjclass[2020]{46B04, 46B20, 47A12, 46E40}
\keywords{second numerical index, numerical radius, skew-hermitian operators, vector-valued function spaces, Bochner spaces, extremally disconnected spaces, formal verification}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $25$ of $25$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/second-numerical-index-hilbert-function-spaces}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
The second numerical index $n'(X)$ of a nonzero real Banach space $X$ is the largest $k$ with $v(T)\ge k\|T+Z(X)\|$ for bounded $T$, where $v$ is numerical radius and $Z(X)=\{T:v(T)=0\}$. Let $H$ be a real Hilbert space ($\dim H\ge 2$), $K$ a compact Hausdorff space ($|K|\ge 2$), and $c=9\sqrt{21}/49$ ($0.8416<c<0.8417$). We prove $n'=c$ for $c_0(\Gamma,H)$, bounded families $\ell_\infty(\Gamma,H)$, and $\ell_1(\Gamma,H)$ ($|\Gamma|\ge 2$); extremally disconnected $C(K,H)$ ($\dim H<\infty$); $L_\infty(\mu,H)$ ($\sigma$-finite $\mu$, $\dim L_\infty(\mu)\ge 2$, $\dim H<\infty$); $L_1(\mu,H)$ ($\dim L_1(\mu)\ge 2$, $H$ separable); and $C(K,H)^*$ ($\dim H<\infty$). Also $n'(C(K,H))\le c$, and $n'(C(K,H))\ge 1/2$ if $\dim H<\infty$, with equality under a retraction criterion covering every non-isolated $G_\delta$ point, giving $n'(C(K,H)^*)-n'(C(K,H))>0.3416$. At a non-isolated $G_\delta$ point with $\dim H=\infty$, $n'(C(K,H))<0.4757$, while $0.2335<n'(c(\ell_2))<0.4757$. Lean~4 checks $32$ compared declarations ($14$ theorems, $7$ propositions, $9$ corollaries, $2$ lemmas). No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/second-numerical-index-hilbert-function-spaces}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

For nonzero real Banach $X$, $v(T)=\sup|x^*(Tx)|$ on states and $Z(X)=\{v(T)=0\}$ is its closed Lie algebra of skew-hermitian operators. Kim, Lee, Mart\'{i}n, and Mer\'{i}~\cite{klmm2016} defined the \emph{second numerical index} $\np(X)=\inf\{v(T):\qn{T}{X}=1\}$, the largest $k$ with $v(T)\ge k\,\qn{T}{X}$. Real Hilbert $H$ ($\dim H\ge 2$) has classical index $0$ and $\np(H)=1$~\cite{klmm2016}. Mart\'{i}n and Pay\'{a}~\cite{martinpaya2000} proved classical-index stability for $c_0,\ell_1,\ell_\infty$-sums (Proposition~1) and $C(K,X),L_1(\mu,X)$ (Theorems~5, 8). On Hilbert-valued spaces, $\np$ drops below $1$, governed by $\cc=\sqrt{243/343}=9\sqrt{21}/49$ ($\val{c_lo_4}<\cc<\val{c_hi_4}$, rounded outward), $K$, and $\dim H$.

\textbf{Prior work and contributions.} In~\cite{klmm2016} (22~July 2017 revision, Section~\ref{sec:scope} aligns arXiv~v1), $\np(C(K,\ell_2^2))\le\sqrt{3}/2$ ($|K|\ge 2$, arXiv~v1 Proposition~7.7 on $Z$) and $1/2\le\np(H\oplus_\infty H)\le\sqrt{3}/2$, with Problems~9.4 ($\np(X^*)\le\np(X)$?) and~9.6 ($\np(X_\R)$). Two unrefereed author preprints cover special cases. First,~\cite{hughes2026hilbertsum} proved $\np(H\oplus_\infty H)=\np(H\oplus_1 H)=\cc$ ($\dim H\ge 2$) via Section~\ref{sec:planar}. Second,~\cite{hughes2026ck} treated $\ell_2^d$ ($d\ge 2$) in headline Lean results ($Z$, $\np\ge 1/2$, non-isolated $G_\delta$ equality, $\np(\ell_1(\Gamma,\ell_2^d))\ge 1/\sqrt{2}$, countably infinite $K$ counterexample to Problem~9.4), with a written $Z(C(K,H))$ proof and a Section~7 remark conditional on~\cite{hughes2026hilbertsum} Lemma~20 giving $\np=\cc$ for $\ell_1(\Gamma,\ell_2^d)$ ($|\Gamma|\ge 2$), $C(K,\ell_2^d)^*$ (countably infinite $K$), finite $|K|\ge 3$, and $c_0(\ell_2^d)$. We give unconditional proofs and Lean~4 comparisons across all $\Gamma,K,\mu,\dim H$ (Table~\ref{tab:master-summary}).

\begin{table}[htbp]\papertablefit{1}
\centering
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\caption{Exact values, bounds, and theorem hypotheses for $\np(X)$ ($\cc=\sqrt{243/343}=9\sqrt{21}/49$, $\val{c_lo_4}<\cc<\val{c_hi_4}$).}\label{tab:master-summary}
\begin{tabular}{@{}%
  >{\raggedright\arraybackslash}p{0.18\textwidth}%
  >{\raggedright\arraybackslash}p{0.31\textwidth}%
  >{\raggedright\arraybackslash}p{0.19\textwidth}%
  >{\raggedright\arraybackslash}p{0.16\textwidth}%
  >{\raggedright\arraybackslash}p{0.12\textwidth}@{}}
\toprule
Space $X$ & Base / measure hypothesis & Fibre $H$ & Value or bound & Ref.\\
\midrule
$c_0,\ell_\infty,\ell_1(\Gamma,H)$ & $|\Gamma|\ge 2$ ($|\Gamma|=1\Rightarrow 1$) & Real Hilbert, $\dim H\ge 2$ & $\np=\cc$ (proj.\ $P$) & Thms.~\ref{thm:c0}--\ref{thm:ell1}, Prop.~\ref{prop:singleton}\\
$C(K,H)$ (upper/fin.) & Compact Hausdorff, $|K|\ge 2$ (fin.\ $\Rightarrow =$) & Real Hilbert, $\dim H\ge 2$ & $\np\le\cc$ ($=$ if fin.) & Prop.~\ref{prop:ck-upper}, Cor.~\ref{cor:finite-K}\\
$C(K,H)$ (ext.\ disc.) & Extremally disc., $|K|\ge 2$ (proj.\ $K\ne\emptyset$) & Finite-dim., $\dim H\ge 2$ & $\np=\cc$ (proj.\ $P$) & Thm.~\ref{thm:ext-disc}, Cor.~\ref{cor:stone-cech}\\
$L_\infty(\mu,H),L_\infty(\mu,\C)_\R$ & $\sigma$-finite $\mu$, $\dim L_\infty(\mu,\R)\ge 2$ & Finite-dim., $\dim H\ge 2$ & $\np=\cc$ (proj.\ $P$) & Cors.~\ref{cor:linfty}, \ref{cor:linfty-complex}\\
$C(K,H)$ (lower) & Compact Hausdorff, $K\ne\emptyset$ & Nonzero finite-dim. & $\np\ge 1/2$ & Thm.~\ref{thm:ck-half}\\
$C(K,H)$ (retr./$G_\delta$) & Closed $F$, $K\setminus F$ not $C^*$-emb.\ + retr./ext.\ ($G_\delta$, cubes, $\alpha(D)$, $\beta L$) & Finite-dim., $\dim H\ge 2$ & $\np=1/2$ & Thms.~\ref{thm:retraction}, \ref{thm:witness-cubes}, \ref{thm:bd-witness}; Cor.~\ref{cor:gdelta-half}\\
$L_1(\mu,H),L_1(\mu,\C)_\R$ & Arbitrary $\mu$, $\dim L_1(\mu,\R)\ge 2$ (rank $1\Rightarrow 1$) & Sep., $\dim H\ge 2$ ($\le\cc$ any $\dim H\ge 2$) & $\np=\cc$ (proj.\ $P$) & Props.~\ref{prop:l1-upper}--\ref{prop:l1-rank-one}; Thms.~\ref{thm:l1-proj}, \ref{thm:l1}; Cor.~\ref{cor:complex}\\
$C(K,H)^*$ (dual gap) & Compact Hausdorff, $|K|\ge 2$ (gap: non-isol.\ $G_\delta$ or Thm.~\ref{thm:retraction}) & Finite-dim., $\dim H\ge 2$ & $\np=\cc$; gap $>\val{gap_lower_4}$ & Prop.~\ref{prop:dual-isometry}, Thm.~\ref{thm:dual}; Cors.~\ref{cor:dual-gap-gdelta}--\ref{cor:dual-gap-interval}\\
$C(K,H)$ ($\dim H=\infty$) & Infinite compact Hausdorff $K$ & Real inner product, $\dim H=\infty$ & $\np\le 1/2$ & Thm.~\ref{thm:inf-upper}\\
$C(K,H)$ (breach) & Non-isolated $G_\delta$ point in $K$ & Real inner product, $\dim H=\infty$ & $\le 25/\sqrt{2762}<\val{breach_dec_4}$ & Thm.~\ref{thm:breach}\\
$c(\ell_2)=C(\omega+1,\ell_2)$ & One-point compactification $\omega+1$ & $H=\ell_2$ (Rem.~\ref{rem:pos-separable}: sep.) & $\val{pos_dec_4}<\np\le 25/\sqrt{2762}$ & Thms.~\ref{thm:breach}, \ref{thm:positivity}\\
\bottomrule
\end{tabular}
\end{table}

\textbf{Method and verification.} Three tools drive Table~\ref{tab:master-summary}. First, Lemmas~\ref{lem:planar}--\ref{lem:hilbert-row}, localized per site (sequences), by order completeness and Baire category (extremally disconnected $K$, $L_\infty$), and by Kantorovich modulus and partitions ($L_1$), give contractive $P:\Lop(X)\to Z(X)$ with $\nrm{T-P(T)}\le\cc^{-1}v(T)$. Second, for $2\le\dim H<\infty$, retractions or contractive constant-preserving extensions onto closed $F$ with $K\setminus F$ not $C^*$-embedded force $\np=1/2$, and $C(K,H)^*\cong L_1(\mu,H)$ gives $\cc$ (gap $>\val{gap_lower_4}$). Third, for $\dim H=\infty$, compact-range vanishing gives $\np\le 1/2$ on infinite $K$ and $25/\sqrt{2762}<\val{breach_dec_4}$ at a non-isolated $G_\delta$ point (Box~1), and finite-rank cutoffs give $\np(c(\ell_2))\ge b=1/(\cc^{-1}+\sqrt{2}(\cc^{-1}+1))>\val{pos_dec_4}$ (Figure~\ref{fig:arch}). Lean~4~\cite{demoura2021} + Mathlib~\cite{mathlib2020} checks $32$ compared declarations ($25$ main, $7$ additional, Sections~\ref{sec:lean}--\ref{sec:trust-boundary}). No human mathematician has yet refereed the proof.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: rational row behind $25/\sqrt{2762}$ (run verbatim by \texttt{compute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from fractions import Fraction as F
a, b = F(24, 25), F(-7, 25)
assert a*a + b*b == 1
row = (-a/2 + b, -(a + 1))
q2 = row[0]**2 + row[1]**2
assert row == (F(-19, 25), F(-49, 25))
assert q2 == F(2762, 625)
assert 1/q2 < F(1, 4) < F(243, 343)
print(q2, 1/q2)
\end{Verbatim}
\end{paperbox}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.56\textwidth]{figures/discovery_architecture.png}
  \caption{Dependencies. Planar bound drives $\cc$, local $C(K,H)$ gives $Z$, $1/2$, and witnesses, dual $L_1$ gives $\cc$, right shows $\dim H=\infty$.}\label{fig:arch}
\end{figure}

\section{Definitions and Basic Tools}\label{sec:prelim}

Unless noted, $X$ is nonzero real Banach (complex spaces over $\R$), with $S_X,B_X,X^*,\Lop(X)$, states $\Pi(X)=\{(x,x^*)\in S_X\times S_{X^*}:x^*(x)=1\}$, $v(T)=\sup_{\Pi(X)}|x^*(Tx)|$, $Z(X)=\{v(T)=0\}$, and $\np(X)=\inf\{v(T):\qn{T}{X}=1\}$~\cite{klmm2016}. On real inner product $H$, $\Lskew(H)=\{L\in\Lop(H):\ip{u}{Lu}=0\}$. On Hilbert $H$, $A=\operatorname{sym}A+\operatorname{skew}A$ contractively and $v(A)=\nrm{\operatorname{sym}A}$. Write $\chi_E$ for indicators.

\begin{remark}[Normed spaces]\label{rem:normed}
The definitions of $\Pi(X),v,Z(X),\qn{T}{X}$ need only norms (with $\sup\emptyset=0$, $v(T)=0$, and $\np(\{0\})=0$ on $\{0\}$ by empty infimum). By Hahn--Banach, Lemmas~\ref{lem:basic}--\ref{lem:small-s} hold on every \emph{nonzero} real normed space.
\end{remark}

\begin{lemma}[Basic facts]\label{lem:basic}
For nonzero real Banach (or normed) $X$: \textup{(a)} for $T\in\Lop(X)$ and $S\in Z(X)$, $v(T)\le\qn{T}{X}\le\nrm{T-S}$; \textup{(b)} $0\le\np(X)\le 1$; \textup{(c)} surjective linear isometries preserve $v,Z,\np$; \textup{(d)} if $P:\Lop(X)\to Z(X)$ satisfies $\nrm{T-P(T)}\le\lambda v(T)$ for all $T\in\Lop(X)$ ($\lambda>0$), then $\np(X)\ge 1/\lambda$; \textup{(e)} if $T\in\Lop(X)$ has $v(T)\le a$ and $\qn{T}{X}\ge b>0$, then $\np(X)\le a/b$.
\end{lemma}

\begin{proof}
(a) $v(T)\le v(T-S)\le\nrm{T-S}$. (b) $v(I)=1$ gives $I\notin Z(X)$; unit cosets have $v\le 1$. (c) $(x,x^*)\in\Pi(X)\Leftrightarrow(Ux,x^*\circ U^{-1})\in\Pi(Y)$ and conjugation is isometric. (d) $\qn{T}{X}\le\nrm{T-P(T)}\le\lambda v(T)$. (e) Scale by $\qn{T}{X}^{-1}$.
\end{proof}

\begin{lemma}[Small-$s$ criterion]\label{lem:small-s}
If $T\in\Lop(X)$, $a,b\ge 0$, $s_0>0$ satisfy $\nrm{I+\sigma sT}\le 1+as+bs^2$ (or $\sqrt{1+2as+bs^2}$) for $\sigma=\pm 1$ and $0<s<s_0$, then $v(T)\le a$.
\end{lemma}

\begin{proof}
On $\Pi(X)$, $1+\sigma sx^*(Tx)\le 1+as+bs^2\Rightarrow\sigma x^*(Tx)\le a+bs\to a$; note $(1+as+\tfrac{b}{2}s^2)^2\ge 1+2as+bs^2$.
\end{proof}

\section{The Planar Inequality and the Hilbert Row}\label{sec:planar}

Following~\cite{hughes2026hilbertsum}, we prove $\cc=\sqrt{243/343}=9\sqrt{21}/49$ self-containedly. Put $G(r)=(5-r)(r^2-2r-1)^2/(4(3r+1))$ on $[0,1]$.

\begin{lemma}[Scalar inequality]\label{lem:scalar}
On $[0,1]$, $343/243-G(r)=(3r-1)^2(27r^3-225r^2+441r+157)/(972(3r+1))$ with positive cubic factor; thus $G(r)\le\cc^{-2}$, with equality only at $r=1/3$.
\end{lemma}

\begin{proof}
Clearing $972(3r+1)$ gives $243r^5-2187r^4+5346r^3-1458r^2-501r+157$ on both sides, and $441r\ge 225r^2$ keeps the cubic $\ge 157$.
\end{proof}

\begin{lemma}[Planar inequality]\label{lem:planar}
For symmetric real $2\times 2$ matrix $S$ and $b\in\R^2$, $\max_{u\in S_{\R^2}}(\nrm{Su}+|\ip{b}{u}|)\le\cc^{-1}\max_{v\in S_{\R^2}}|\ip{Sv}{v}+\ip{b}{v}|$.
\end{lemma}

\begin{proof}
With $v_\theta=(\cos\theta,\sin\theta)$, $(S,b)\mapsto P(\theta)=\ip{Sv_\theta}{v_\theta}+\ip{b}{v_\theta}$ bijects onto the $5$-dimensional space $\mathcal{T}$ of degree-$\le 2$ real trigonometric polynomials. Let $F(P)$ be the left maximum and $N(P)=\max|P|$. By Minkowski's theorem, convex continuous $F$ on compact $\mathcal{B}=\{N\le 1\}$ reduces $F\le\cc^{-1}$ to extreme points (rotations shift $\theta$ and negation flips $P$, preserving $F,N$). Constants $P=\pm 1$ give $F=1$. For nonconstant extreme $P$, circle zeros of $z^2(1\mp P)$ ($z=e^{i\theta}$, degree $\le 4$) have even order summing to $\le 4$ per sign. If total contact order $m\le 4$, vanishing at each order-$k$ contact $\theta_0$ gives $m\le 4$ linear constraints in $\mathcal{T}$, yielding nonzero $Q\in\mathcal{T}$ with $|Q(\theta)|\le\kappa'|\theta-\theta_0|^k$ and $1-|P(\theta)|\ge\kappa|\theta-\theta_0|^k$ nearby. Compactness bounds $1-|P|$ below off contacts, so $|Q|\le M(1-|P|)$ and $P\pm M^{-1}Q\in\mathcal{B}$, contradicting extremality. Thus $m\ge 6$, so one sign has order $4$ and the other is attained. Negating if needed, $1-P$ has two double roots or one quadruple root on the circle and $\min P=-1$. Shifting $\theta$ (and adding $\pi$ if needed) places two double roots symmetrically about $0$ (or a quadruple root at $0$) with $z^2(1-P)\propto z^2(\cos\theta-a)^2=(z^2-2az+1)^2/4$ ($a\in[0,1]$), so $1-P=k(\cos\theta-a)^2$ and $\min P=-1$ gives $k=2/(1+a)^2$. Putting $r=(1-a)/(1+a)\in[0,1]$, $A=(1+2r-r^2)/2$, and $u=(x,y)\in S_{\R^2}$ gives $S=\operatorname{diag}(-r^2,A)$, $b=(1-r^2,0)$, and $\nrm{Su}^2=A^2-Dx^2$ with $D=A^2-r^4=(1-r)(1+3r)(1+r)^2/4\ge 0$. For $r=1$, $F=1$. For $r<1$, Cauchy--Schwarz on $(\sqrt{A^2-Dx^2},\sqrt{D}|x|)$ and $(1,(1-r^2)/\sqrt{D})$ gives $(\nrm{Su}+|\ip{b}{u}|)^2\le A^2(1+4(1-r)/(1+3r))=G(r)\le\cc^{-2}$ (Lemma~\ref{lem:scalar}).
\end{proof}

\begin{lemma}[Hilbert row]\label{lem:hilbert-row}
For real Hilbert $H$ ($\dim H\ge 2$), $A\in\Lop(H)$, $S=\operatorname{sym}A$, nonempty bounded symmetric $\Phi\subset H^*$ and $q(u)=\sup_{\Phi}\varphi(u)$, $\sup_{S_H}(\nrm{Su}+q(u))\le\cc^{-1}\sup_{S_H}(|\ip{Au}{u}|+q(u))$.
\end{lemma}

\begin{proof}
Let $M$ be the right supremum. Given $u\in S_H,\varepsilon>0$ and $\varphi\in\Phi$ with $\varphi(u)>q(u)-\varepsilon$, pick a $2$-plane $E\ni u,Su$ ($S_E=Q_ES|_E$) and $b\in E$ representing $\varphi|_E$. Since $|\ip{S_Ev}{v}+\ip{b}{v}|\le M$ on $S_E$, Lemma~\ref{lem:planar} gives $\nrm{Su}+q(u)-\varepsilon\le\cc^{-1}M$. Let $\varepsilon\to 0$.
\end{proof}

\begin{lemma}[Rows and columns]\label{lem:rows}
Let $H$ be real Hilbert ($\dim H\ge 2$) and $Y$ real Banach. \textup{(a)} On $H\oplus_\infty Y$ with $T(u,z)_H=Au+Bz$ ($S=\operatorname{sym}A$), $|\ip{v}{Av}|+|\ip{v}{Bz}|\le v(T)$ ($v\in S_H,z\in B_Y$) and $\sup_{B_H\times B_Y}\nrm{Su+Bz}=\sup_{S_H}(\nrm{Sv}+\nrm{B^*v})\le\cc^{-1}v(T)$. \textup{(b)} On $H\oplus_1 Y$ with $T(u,0)=(Au,Cu)$, $|\ip{u}{Au}|+\nrm{Cu}\le v(T)$ ($u\in S_H$) and $\sup_{S_H}(\nrm{Su}+\nrm{Cu})\le\cc^{-1}v(T)$.
\end{lemma}

\begin{proof}
(a) States $((v,\pm z),\ip{v}{\cdot})$ give $|\ip{v}{Av}|+\nrm{B^*v}\le v(T)$, then duality and Lemma~\ref{lem:hilbert-row} ($\Phi=\{\ip{\cdot}{Bz}\}$). (b) States $((u,0),(\ip{u}{\cdot},\Lambda))$ ($\Lambda\in B_{Y^*}$), Hahn--Banach, and Lemma~\ref{lem:hilbert-row} ($\Phi=\{\Lambda\circ C\}$).
\end{proof}

\begin{lemma}[Plane witness]\label{lem:witness}
For real Hilbert $H$ ($\dim H\ge 2$), orthonormal $e_1,e_2\in H$, and $Au=7\ip{u}{e_1}e_1-\ip{u}{e_2}e_2$: \textup{(a)} $|\ip{Au}{u}|+8|\ip{u}{e_2}|\le 9$ ($u\in B_H$, equality at $e_2$); \textup{(b)} $\sup_{S_H}(\nrm{Au}+8|\ip{u}{e_2}|)=7\sqrt{7/3}$; \textup{(c)} $\sup_{S_H}(\nrm{(A-K)u}+8|\ip{u}{e_2}|)\ge 7\sqrt{7/3}$ ($K\in\Lskew(H)$); \textup{(d)} $9/(7\sqrt{7/3})=\cc$; \textup{(e)} $\nrm{u+\sigma sAu}^2\le 1+2\sigma s\ip{Au}{u}+49s^2$ ($u\in B_H,s>0,\sigma=\pm 1$).
\end{lemma}

\begin{proof}
Put $t=|\ip{u}{e_2}|,q_0=7\sqrt{7/3}>8$. (a) On $S_H$, $|\ip{Au}{u}|\le\max(7-8t^2,t^2)$, $9-(7-8t^2+8t)=2(2t-1)^2\ge 0$, $9-(t^2+8t)=(1-t)(9+t)\ge 0$. (b) $\nrm{Au}^2\le 49-48t^2$ and $(q_0-8t)^2-(49-48t^2)=112(t-\sqrt{7/12})^2\ge 0$ (attained at $\sqrt{5/12}\,e_1+\sqrt{7/12}\,e_2$). (c) On $E=\operatorname{span}\{e_1,e_2\}$ with quarter-turn $J$, $Q_EK|_E=\tau J$; $g(\tau)=\max_{S_E}(\nrm{(A-\tau J)u}+8|\ip{u}{e_2}|)$ is convex and even via $Re_1=e_1,Re_2=-e_2$, so $g(\tau)\ge g(0)=q_0$. (d)--(e) $81/q_0^2=243/343$ and $\nrm{Au}\le 7$.
\end{proof}

\section{Sequence Spaces and Finite Compact Spaces}\label{sec:seq}

For $\Gamma\ne\emptyset$ and real Hilbert $H$, $\ell_\infty,c_0,\ell_1(\Gamma,H)$ carry standard norms; $\delta_j\otimes u$ sits at $j$, and bounded $L=(L_j)$ acts by $(\operatorname{diag}(L)x)_j=L_jx_j$.

\begin{proposition}[Sequence-space projection]\label{prop:seq-explicit}
For $\Gamma\ne\emptyset$, real Hilbert $H$ ($\dim H\ge 2$), $X\in\{\ell_1,c_0,\ell_\infty\}(\Gamma,H)$, $A_ju=(T(\delta_j\otimes u))_j$ and $W_j=\operatorname{skew}A_j$: \textup{(a)} $Z(X)=\{\operatorname{diag}(L):L\text{ bounded in }\Lskew(H)\}$; \textup{(b)} $P(T)=\operatorname{diag}((W_j))$ is a contractive linear projection onto $Z(X)$ with $\nrm{T-P(T)}\le\cc^{-1}v(T)$; \textup{(c)} if $|\Gamma|\ge 2$, $\np(X)=\cc$.
\end{proposition}

\begin{proof}
Let $\mathcal{D}$ be bounded diagonal skew operators ($M=\sup\nrm{L_j}$). Skewness gives $\nrm{I\pm s\operatorname{diag}(L)}\le\sqrt{1+s^2M^2}$ (preserving $c_0$), so $\mathcal{D}\subset Z(X)$ (Lemma~\ref{lem:small-s}) and $P$ projects contractively onto $\mathcal{D}$. On $\ell_\infty,c_0$, $X\cong H\oplus_\infty Y_j$ ($Y_j=\{x_j=0\}$) and Lemma~\ref{lem:rows}(a) give $\nrm{((T-P(T))x)_j}\le\cc^{-1}v(T)$ ($B_X$). On $\ell_1$, $\nrm{R}=\sup_{j,S_H}\nrm{R(\delta_j\otimes u)}$ and $X\cong H\oplus_1 Y_j$ with Lemma~\ref{lem:rows}(b) give $\nrm{T-P(T)}\le\cc^{-1}v(T)$. Thus $v(T)=0\Rightarrow T=P(T)\in\mathcal{D}$, proving~(a), (b), and $\np(X)\ge\cc$ (Lemma~\ref{lem:basic}(d)). For $|\Gamma|\ge 2$, fix $j_0\ne j_1$, orthonormal $e_1,e_2$, $A$ (Lemma~\ref{lem:witness}), $q_0=7\sqrt{7/3}$. On $\ell_\infty,c_0$, $(T_0x)_{j_0}=Ax_{j_0}+8\ip{x_{j_1}}{e_1}e_2$ ($0$ elsewhere) has $v(T_0)\le 9$ (Lemmas~\ref{lem:witness}(a), \ref{lem:small-s}). For $\operatorname{diag}(L)\in Z$, testing $\delta_{j_0}\otimes w+\delta_{j_1}\otimes\beta e_1$ ($B_H,|\beta|\le 1$) and dualizing gives $\nrm{T_0-\operatorname{diag}(L)}\ge\sup_{S_H}(\nrm{(A+L_{j_0})v}+8|\ip{v}{e_2}|)\ge q_0$ (Lemma~\ref{lem:witness}(c) for $-L_{j_0}$). On $\ell_1$, $(T_1x)_{j_0}=Ax_{j_0}$ and $(T_1x)_{j_1}=8\ip{x_{j_0}}{e_2}e_1$ ($0$ elsewhere) give $\nrm{(I+\sigma sT_1)(\delta_{j_0}\otimes u)}\le 1+9s+\tfrac{49}{2}s^2$ ($0<s<1/7$, Lemma~\ref{lem:witness}(a,e)), so $v(T_1)\le 9$, and testing $\delta_{j_0}\otimes u$ ($S_H$) gives $\qn{T_1}{X}\ge q_0$, hence $\np\le 9/q_0=\cc$.
\end{proof}

\begin{theorem}[The space $c_0(\Gamma,H)$]\label{thm:c0}
For $|\Gamma|\ge 2$, real Hilbert $H$ ($\dim H\ge 2$), and $X=c_0(\Gamma,H)$: \textup{(i)} a continuous linear $P:\Lop(X)\to\Lop(X)$ obeys $\nrm{P(T)}\le\nrm{T}$, $v(P(T))=0$, $P(T)=T$ if $v(T)=0$, and $\nrm{T-P(T)}\le\cc^{-1}v(T)$ for all $T\in\Lop(X)$; \textup{(ii)} $v(T)=0$ if and only if some $C\ge 0$ and $L_j\in\Lskew(H)$ ($\nrm{L_j}\le C$) satisfy $(Tx)_j=L_jx_j$ for all $x,j$; \textup{(iii)} $\np(X)=\cc$.
\end{theorem}

\begin{theorem}[The space $\ell_\infty(\Gamma,H)$]\label{thm:ellinf}
For $|\Gamma|\ge 2$, real Hilbert $H$ ($\dim H\ge 2$), and $X=\ell_\infty(\Gamma,H)$, clauses \textup{(i)}--\textup{(iii)} of Theorem~\ref{thm:c0} hold verbatim.
\end{theorem}

\begin{theorem}[The space $\ell_1(\Gamma,H)$]\label{thm:ell1}
For $|\Gamma|\ge 2$, real Hilbert $H$ ($\dim H\ge 2$), and $X=\ell_1(\Gamma,H)$, clauses \textup{(i)}--\textup{(iii)} of Theorem~\ref{thm:c0} hold verbatim.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:c0}--\ref{thm:ell1}]
Immediate from Proposition~\ref{prop:seq-explicit}(a)--(c).
\end{proof}

\begin{proposition}[One coordinate]\label{prop:singleton}
If $|\Gamma|=1$ and $H$ is nonzero real Hilbert, $\np(\ell_1(\Gamma,H))=\np(c_0(\Gamma,H))=\np(\ell_\infty(\Gamma,H))=1$.
\end{proposition}

\begin{proof}
Each is isometric to $H$, where $\operatorname{skew}A\in Z(H)$ and $\nrm{A-\operatorname{skew}A}=v(A)$ give $\np(H)=1$ (Lemma~\ref{lem:basic}(b,d)).
\end{proof}

\begin{corollary}[Finite $K$]\label{cor:finite-K}
If $K$ is finite Hausdorff ($|K|\ge 2$) and $H$ is real Hilbert ($\dim H\ge 2$), then $\np(C(K,H))=\cc$.
\end{corollary}

\begin{corollary}[Stone--\v{C}ech compactifications]\label{cor:stone-cech}
If $\Gamma$ is discrete ($|\Gamma|\ge 2$) and $H$ is finite-dimensional real Hilbert ($\dim H\ge 2$), then $\np(C(\beta\Gamma,H))=\cc$.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:finite-K}--\ref{cor:stone-cech}]
Finite Hausdorff $K$ is discrete, so $C(K,H)=\ell_\infty(K,H)$ and Theorem~\ref{thm:ellinf}(iii) gives Corollary~\ref{cor:finite-K}. Restriction $x\mapsto x|_\Gamma:C(\beta\Gamma,H)\to\ell_\infty(\Gamma,H)$ is a surjective isometry (bounded families land in compact balls), giving Corollary~\ref{cor:stone-cech} by Lemma~\ref{lem:basic}(c) and Theorem~\ref{thm:ellinf}(iii).
\end{proof}

For infinite $\Gamma$ and $\dim H=\infty$, density keeps $x\mapsto x|_\Gamma$ isometric onto exactly the families with relatively compact range (images of $\beta\Gamma$ are compact, and families with compact range closure extend continuously to $\beta\Gamma$). A family containing an orthonormal sequence shows this image is proper in $\ell_\infty(\Gamma,H)$, and Theorem~\ref{thm:inf-upper} gives $\np(C(\beta\Gamma,H))\le 1/2<\cc=\np(\ell_\infty(\Gamma,H))$.

\section{Local Structure of Operators on \texorpdfstring{$C(K,H)$}{C(K,H)}}\label{sec:ck}

Let $K$ be compact Hausdorff and $H$ real inner product. Write $\mathbf{1}_y\in C(K,H)$ for constant $y$. Bounded strongly continuous $L:K\to\Lop(H)$ defines $M_L\in\Lop(C(K,H))$ by $(M_Lx)(t)=L(t)x(t)$. For $T\in\Lop(C(K,H))$, put $C(t)y=(T\mathbf{1}_y)(t)$ ($\nrm{C(t)}\le\nrm{T}$, strongly continuous) and $D(t)=\operatorname{skew}C(t)$ for Hilbert $H$.

\begin{lemma}[States at a point]\label{lem:state}
Let $K$ be compact Hausdorff, $H$ nonzero real inner product, $T\in\Lop(C(K,H))$, $t\in K$, $\rho\in C(K,[0,1])$ with $\rho(t)=1$, and $A_\rho y=(T(\rho\mathbf{1}_y))(t)$. For $v\in S_H$ and $z\in B_{C(K,H)}$, $|\ip{v}{A_\rho v}|+|\ip{v}{(T((1-\rho)z))(t)}|\le v(T)$.
\end{lemma}

\begin{proof}
States $(x_\pm,\varphi)$ with $x_\pm=\rho\mathbf{1}_v\pm(1-\rho)z$ and $\varphi(x)=\ip{v}{x(t)}$ give $|\ip{v}{A_\rho v}\pm\ip{v}{(T((1-\rho)z))(t)}|\le v(T)$.
\end{proof}

\begin{lemma}[Two-plane lemma]\label{lem:two-plane}
Let $H$ be nonzero real Hilbert, $S\in\Lop(H)$ symmetric, $B\in\Lop(H)$, $R=\operatorname{skew}B$, $V\ge 0$. If $|\ip{v}{Sv}|+\nrm{B^*v}\le V$ on $S_H$, then $\nrm{(S+R)u}\le|\ip{u}{Su}|+V$ on $S_H$.
\end{lemma}

\begin{proof}
For $u\in S_H$, write $(S+R)u=\ip{u}{Su}u+y_\perp$ ($y_\perp\perp u$). If $y_\perp\ne 0$, put $w=y_\perp/\nrm{y_\perp}$ and diagonalize $Q_ES|_E$ on $E=\operatorname{span}\{u,w\}$ in orthonormal $\{e,g\}$ (eigenvalues $\lambda,\mu$). With $u=\cos\theta\,e+\sin\theta\,g,w=\sigma(-\sin\theta\,e+\cos\theta\,g)$, $\ip{w}{Su}=\tfrac{1}{2}\sigma\sin 2\theta(\mu-\lambda)$ and $\ip{w}{Ru}=\tfrac{1}{2}\sigma(\ip{B^*g}{e}-\ip{B^*e}{g})$, giving $\nrm{y_\perp}\le\tfrac{1}{2}(|\lambda|+\nrm{B^*e}+|\mu|+\nrm{B^*g})\le V$.
\end{proof}

\begin{proposition}[Pointwise estimate]\label{prop:pointwise}
For compact Hausdorff $K$, nonzero real Hilbert $H$, $T\in\Lop(C(K,H))$, $x\in C(K,H)$ and $t\in K$, $\nrm{(Tx)(t)-D(t)x(t)}\le 2v(T)\nrm{x}$.
\end{proposition}

\begin{proof}
For $V=v(T),t\in K,x\in B_{C(K,H)},\varepsilon>0$, take Urysohn $\rho\in C(K,[0,1])$ ($\rho(t)=1$, supported in $\{\nrm{x-x(t)}<\varepsilon\}$). Put $A=A_\rho,By=(T((1-\rho)\mathbf{1}_y))(t),S=\operatorname{sym}A,R=\operatorname{skew}B$, so $A-D(t)=S-R$ and $|\ip{v}{Sv}|+\nrm{B^*v}\le V$ (Lemma~\ref{lem:state}, $z=\mathbf{1}_y$). As $x=\rho\mathbf{1}_{x(t)}+(1-\rho)x+\rho(x-\mathbf{1}_{x(t)})$, $(Tx)(t)-D(t)x(t)=(S-R)x(t)+(T((1-\rho)x))(t)+r$ ($\nrm{r}\le\varepsilon\nrm{T}$). On $S_H$, Lemmas~\ref{lem:two-plane}, \ref{lem:state} give $|\ip{(S+R)u}{x(t)}|\le|\ip{u}{Su}|+V$ and $|\ip{u}{(T((1-\rho)x))(t)}|\le V-|\ip{u}{Su}|$. Add, take $\sup_u$, and let $\varepsilon\to 0$.
\end{proof}

\begin{proposition}[Skew multipliers on $C(K,H)$]\label{prop:lie-ck}
Let $K$ be compact Hausdorff (possibly empty) and $H$ real inner product (not necessarily complete). Then $v(T)=0$ for $T\in\Lop(C(K,H))$ if and only if some $L:K\to\Lop(H)$ and $M\ge 0$ satisfy: \textup{(a)} $\nrm{L(t)}\le M$; \textup{(b)} $t\mapsto L(t)y$ continuous ($y\in H$); \textup{(c)} $\ip{u}{L(t)w}=-\ip{L(t)u}{w}$; \textup{(d)} $(Tx)(t)=L(t)x(t)$ for all $x,t$.
\end{proposition}

\begin{proof}
$K=\emptyset$ or $H=\{0\}$ is trivial (Remark~\ref{rem:normed}). Given $L$, $\ip{u}{L(t)u}=0$ gives $\nrm{I\pm sT}\le\sqrt{1+M^2s^2}$, so $v(T)=0$ (Lemma~\ref{lem:small-s}). Conversely, if $v(T)=0$, put $L=C$ ((a),(b)). For $\rho\in C(K,[0,1])$ ($\rho(t)=1$), Lemma~\ref{lem:state} gives $\ip{v}{A_\rho v}=0$ and $(T((1-\rho)z))(t)=0$ ($z=\mathbf{1}_y\Rightarrow A_\rho=C(t)$, giving~(c)). Urysohn $\rho$ on $\{\nrm{x-x(t)}<\varepsilon\}$ gives $\nrm{(Tx)(t)-C(t)x(t)}\le\varepsilon\nrm{T}\to 0$.
\end{proof}

Over $\C$, \cite[Theorem~4]{flemingjamison1980} characterized Hermitian multipliers via $i$-perturbations. Over $\R$, Proposition~\ref{prop:lie-ck} extends~\cite[arXiv~v1, Proposition~7.7]{klmm2016} and~\cite{hughes2026ck} to all real inner product spaces.

\begin{proposition}[Finite-dimensional projection]\label{prop:ck-half-proj}
For nonempty compact Hausdorff $K$ and nonzero finite-dimensional real Hilbert $H$, $D:K\to\Lskew(H)$ is norm continuous, $M_D\in Z(C(K,H))$, $\nrm{T-M_D}\le 2v(T)$, and $T\mapsto M_D$ projects contractively onto $Z(C(K,H))$.
\end{proposition}

\begin{proof}
A finite orthonormal basis makes $C,D$ norm continuous ($\nrm{D}\le\nrm{T}$). Apply Propositions~\ref{prop:pointwise} and~\ref{prop:lie-ck} ($C=D=L$ on $Z$, $D=0$ if $d=1$).
\end{proof}

\begin{theorem}[Lower bound $1/2$]\label{thm:ck-half}
For nonempty compact Hausdorff $K$ and nonzero finite-dimensional real Hilbert $H$, $\np(C(K,H))\ge 1/2$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:ck-half-proj} and Lemma~\ref{lem:basic}(d) ($\lambda=2$).
\end{proof}

For $\dim H=\infty$, $C(\cdot)^*y$ need not be strongly continuous, and $1/2$ fails for suitable $K$ (Section~\ref{sec:inf}).

\begin{lemma}[$G_\delta$ separator]\label{lem:gdelta-separator}
If $t_0$ is a non-isolated $G_\delta$ point of compact Hausdorff $K$, some $p\in C(K,[0,1])$ has $p^{-1}(0)=\{t_0\}$ and $t_n\in K\setminus\{t_0\}$ have $r_n=p(t_n)\downarrow 0$ strictly; every such $(t_n)$ is distinct and converges to $t_0$.
\end{lemma}

\begin{proof}
Write $\{t_0\}=\bigcap W_n$ (open), pick Urysohn $p_n$ ($p_n(t_0)=0,p_n=1$ off $W_n$, or $0$ if $W_n=K$), set $p=\sum 2^{-n}p_n$. Compactness gives $\min_{K\setminus N}p>0$ for open $N\ni t_0$. Pick $t_{n+1}\ne t_0$ in $\{p<\min(r_n,1/n)\}$.
\end{proof}

\section{Extremally Disconnected Spaces and \texorpdfstring{$L_\infty$}{L-infinity}}\label{sec:ext-disc}

A space is \emph{extremally disconnected} if every open set has open closure. Write $C(K)_+=\{f\in C(K,\R):f\ge 0\}$, and call $R\in\Lop(C(K,\R))$ positive if $R(C(K)_+)\subseteq C(K)_+$.

\begin{proposition}\label{prop:ck-upper}
If $K$ is compact Hausdorff ($|K|\ge 2$) and $H$ is real Hilbert ($\dim H\ge 2$), then $\np(C(K,H))\le\cc=\sqrt{243/343}$.
\end{proposition}

\begin{proof}
Pick distinct $t_1,t_2\in K$, Urysohn $\rho$ ($\rho(t_1)=1,\rho(t_2)=0$), orthonormal $e_1,e_2\in H$, and $A$ (Lemma~\ref{lem:witness}). Set $(T_0x)(t)=\rho(t)(Ax(t)+8\ip{x(t_2)}{e_1}e_2)$ ($\nrm{T_0}\le 15$). Lemmas~\ref{lem:witness}(a), \ref{lem:small-s} give $v(T_0)\le 9$. For $M_L\in Z$, testing $x_{w,\sigma}=\rho w+(1-\rho)\sigma e_1$ ($w\in B_H,\sigma=\pm 1$) at $t_1$ and dualizing gives $\nrm{T_0-M_L}\ge\sup_{S_H}(\nrm{(A+L(t_1))v}+8|\ip{v}{e_2}|)\ge 7\sqrt{7/3}$ (Lemma~\ref{lem:witness}(c) for $-L(t_1)$), so $\np\le\cc$ (Lemma~\ref{lem:witness}(d)).
\end{proof}

\begin{theorem}\label{thm:ext-disc}
Let $K$ be nonempty, extremally disconnected and compact Hausdorff, and $H$ finite-dimensional real Hilbert ($\dim H\ge 2$). \textup{(i)} Some continuous linear $P:\Lop(C(K,H))\to\Lop(C(K,H))$ obeys $\nrm{P(T)}\le\nrm{T}$, $v(P(T))=0$, $P(T)=T$ if $v(T)=0$, and $\nrm{T-P(T)}\le\cc^{-1}v(T)$ for all $T$. \textup{(ii)} If $|K|\ge 2$, $\np(C(K,H))=\cc$.
\end{theorem}

\begin{lemma}\label{lem:dedekind}
On extremally disconnected compact Hausdorff $K$, every nonempty bounded-below (resp.\ bounded-above) $\mathcal{F}\subseteq C(K,\R)$ has $\inf_{C(K)}\mathcal{F}$ (resp.\ $\sup_{C(K)}\mathcal{F}$) in $C(K,\R)$.
\end{lemma}

\begin{proof}
Negation gives $\sup$ from $\inf$. For $p_0=\inf_{\mathcal{F}}f\ge m_0$, $\{p_0<r\}$ is open. Set $g(t)=\sup\{\inf_U p_0:U\ni t\text{ open}\}$. Then $m_0\le g\le p_0$, $\{g>r\}$ is open, and on $U_r=\{g>r\}$, $p_0\ge r$ on open $\overline{U_r}$, so $g\ge r$ on $\overline{U_r}$ and $\overline{\{g\ge c_0\}}\subseteq\bigcap_n\overline{\{g>c_0-1/n\}}\subseteq\{g\ge c_0\}$ gives $g\in C(K,\R)$. Continuous $h\le p_0$ obeys $h\le g$.
\end{proof}

\begin{lemma}\label{lem:regular}
On extremally disconnected compact Hausdorff $K$, every $R\in\Lop(C(K,\R))$ writes as $R=R^+-R^-$ with positive $R^\pm\in\Lop(C(K,\R))$.
\end{lemma}

\begin{proof}
On $C(K)_+$, Lemma~\ref{lem:dedekind} sets $|R|(f)=\sup_{C(K)}\{|Rg|:|g|\le f\}\le\nrm{R}\nrm{f}_\infty\chi_K$. If $|g_i|\le f_i$, $|Rg_1|+|Rg_2|=\max|R(g_1\pm g_2)|\le|R|(f_1+f_2)$. Conversely, $|g|\le f_1+f_2$ splits via $g_1=\max(-f_1,\min(g,f_1)),g_2=g-g_1$, giving additivity. Extend by $f^+-f^-$ and set $R^\pm=\tfrac{1}{2}(|R|\pm R)$.
\end{proof}

For positive $Q\in\Lop(C(K,\R))$, let $\mu_t^Q$ represent $f\mapsto(Qf)(t)$, $\mathcal{P}$ be finite clopen partitions of $K$, and $d_\pi^Q=\sum_{E\in\pi}\chi_E Q\chi_E\in C(K)_+$.

\begin{lemma}\label{lem:comeager}
For extremally disconnected compact Hausdorff $K$ and positive $Q\in\Lop(C(K,\R))$, $m_Q=\inf_{C(K)}\{d_\pi^Q:\pi\in\mathcal{P}\}$ equals $\mu_t^Q(\{t\})$ on a comeager set $G_Q\subseteq K$.
\end{lemma}

\begin{proof}
Clopen bases and outer regularity give $p_0(t)=\inf_{\mathcal{P}}d_\pi^Q(t)=\mu_t^Q(\{t\})$. Closed $F_n=\{p_0-m_Q\ge 1/n\}$ has empty interior (else clopen $\overline{U}\subseteq F_n$ gives $m_Q+\tfrac{1}{n}\chi_{\overline{U}}\le p_0\le d_\pi^Q$), so $K\setminus G_Q=\bigcup_n F_n$ is meager.
\end{proof}

For nonempty compact Hausdorff $K$, finite-dimensional $H$ (orthonormal basis $e_1,\dots,e_d,d\ge 2$), and $T\in\Lop(C(K,H))$, let $\mu_{ij}^t$ represent $f\mapsto\ip{e_i}{(T(fe_j))(t)}$, $\ip{e_i}{A_0(t)e_j}=\mu_{ij}^t(\{t\})$, and $W_0(t)=\operatorname{skew}A_0(t)$.

\begin{lemma}\label{lem:atomic}
For all $t\in K$, $\sup_{B_{C(K,H)}}\nrm{(Tx)(t)-W_0(t)x(t)}\le\cc^{-1}v(T)$ and $\nrm{A_0(t)}\le\nrm{T}$.
\end{lemma}

\begin{proof}
Put $V=v(T),S_0=\operatorname{sym}A_0(t)$, $\ip{e_i}{B_0x}=\sum_j\int_{K\setminus\{t\}}\ip{e_j}{x}\,d\mu_{ij}^t$ (so $(Tx)(t)=A_0(t)x(t)+B_0x$), $\nu=\sum|\mu_{ij}^t|$. Outer regularity gives open $U\ni t$ with $\nu(U\setminus\{t\})<\varepsilon$. Urysohn $\rho$ on $U$ ($\rho(t)=1$) gives $\nrm{(T(\rho u))(t)-A_0(t)u}<\varepsilon$ ($u\in B_H$, so $\nrm{A_0(t)}\le\nrm{T}$) and $\nrm{(T((1-\rho)z))(t)-B_0z}<\varepsilon$ ($z\in B_{C(K,H)}$). Letting $\varepsilon\downarrow 0$ in Lemma~\ref{lem:state} gives $|\ip{v}{A_0(t)v}|+|\ip{v}{B_0z}|\le V$ ($v\in S_H,z\in B_{C(K,H)}$). Lemma~\ref{lem:hilbert-row} ($\Phi=\{\ip{\cdot}{B_0z}\}$) gives $\sup_{S_H}(\nrm{S_0v}+q(v))\le\cc^{-1}V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ext-disc}]
Split $T_{ij}f=\ip{e_i}{(T(fe_j))(\cdot)}=T_{ij}^+-T_{ij}^-$ (Lemma~\ref{lem:regular}). Lemma~\ref{lem:comeager} gives $m_{ij}=m_{ij}^+-m_{ij}^-\in C(K,\R)$ matching $\mu_{ij}^t(\{t\})$ on comeager (hence dense) $G=\bigcap_{i,j}(G_{ij}^+\cap G_{ij}^-)$. Put $W=\operatorname{skew}(m_{ij})$ and $P(T)=M_W\in Z(C(K,H))$ (Proposition~\ref{prop:lie-ck}). On $G$, $W=W_0$, so Lemma~\ref{lem:atomic} gives $\nrm{T-P(T)}\le\cc^{-1}v(T)$, $\nrm{P(T)}\le\nrm{T}$, linearity of $P$ (via $A_0$), and $P(M_L)=M_L$. Lemma~\ref{lem:basic}(d) and Proposition~\ref{prop:ck-upper} give~(ii).
\end{proof}

\begin{corollary}\label{cor:linfty}
Let $(\Omega,\Sigma,\mu)$ be $\sigma$-finite with $\dim L_\infty(\mu,\R)\ge 2$, $H$ finite-dimensional real Hilbert ($\dim H\ge 2$), and $X=L_\infty(\mu,H)$. Then: \textup{(i)} some continuous linear $P:\Lop(X)\to\Lop(X)$ obeys $\nrm{P(T)}\le\nrm{T}$, $v(P(T))=0$, $P(T)=T$ if $v(T)=0$, and $\nrm{T-P(T)}\le\cc^{-1}v(T)$ for all $T$; \textup{(ii)} $\np(X)=\cc$; \textup{(iii)} $v(S)=0$ if and only if some $C\ge 0$ and strongly measurable $L:\Omega\to\Lop(H)$ (operator norm) have $L(\omega)\in\Lskew(H)$, $\nrm{L(\omega)}\le C$ everywhere, and $(Sf)(\omega)=L(\omega)f(\omega)$ $\mu$-a.e.\ ($f\in X$).
\end{corollary}

\begin{proof}
Write $\Omega=\bigcup_n\Omega_n$ ($\mu(\Omega_n)<\infty$) and pass to equivalent finite $\nu(B)=\sum_n 2^{-n}\mu(B\cap\Omega_n)/(1+\mu(\Omega_n))$. In its measure algebra $\mathfrak{A}$, any $([A_i])$ has join $[A]$ from the union $A$ of a maximizing sequence of countable unions of $A_i$ under $\nu$ ($A_i\setminus A$ is null, else $\nu(A\cup A_i)$ exceeds the supremum, and upper bounds $[B]$ make $A\setminus B$ null), so $\mathfrak{A}$ is complete. Its compact Hausdorff Stone space $K_\mu$ ($\widehat{B}\leftrightarrow[B]$) has a clopen base and is extremally disconnected, as open $U=\bigcup_i\widehat{A_i}$ and $[A]=\sup[A_i]$ forbid nonempty clopen $\widehat{B}\subseteq\widehat{A}\setminus\overline{U}$ (else $[A]-[B]$ is smaller), giving $\overline{U}=\widehat{A}$. Simple $\sum c_k\chi_{A_k}\mapsto\sum c_k\chi_{\widehat{A_k}}$ (disjoint non-null $A_k$) is a unital algebra isometry. Density of simple functions in $L_\infty$ and finitely valued clopen functions in $C(K_\mu,\R)$ extends it to an isometric algebra isomorphism $\Phi:L_\infty(\mu,\R)\to C(K_\mu,\R)$ ($|K_\mu|\ge 2$). In orthonormal basis $e_1,\dots,e_d$, $\widetilde\Phi(\sum f_k e_k)=\sum\Phi(f_k)e_k$ obeys $\nrm{f}^2=\nrm{\sum f_k^2}_\infty=\nrm{\Phi(\sum f_k^2)}_\infty=\nrm{\sum\Phi(f_k)^2}_\infty=\nrm{\widetilde\Phi f}_\infty^2$, a surjective isometry. Theorem~\ref{thm:ext-disc} and Lemma~\ref{lem:basic}(c) give~(i)--(ii) by conjugation. For~(iii), $\widetilde\Phi S\widetilde\Phi^{-1}=M_\Lambda$ (Proposition~\ref{prop:lie-ck}) lifts via bounded measurable $L_{ij}$ of $\Phi^{-1}(\Lambda_{ij})$ ($i<j,L_{ji}=-L_{ij},L_{ii}=0$), and conversely via $\Lambda_{ij}=\Phi(L_{ij})$.
\end{proof}

\begin{corollary}\label{cor:linfty-complex}
If $(\Omega,\Sigma,\mu)$ is $\sigma$-finite with $\dim L_\infty(\mu,\R)\ge 2$, then $\np(L_\infty(\mu,\C)_\R)=\cc=\sqrt{243/343}$.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:linfty}(ii) and Lemma~\ref{lem:basic}(c) via $\C_\R\cong\ell_2^2$.
\end{proof}

\section{The Value \texorpdfstring{$1/2$}{1/2}: a Retraction Criterion and Witnesses}\label{sec:half}

A subset $Y\subseteq K$ is \emph{$C^*$-embedded} if every bounded continuous $Y\to\R$ extends continuously to $K$. A \emph{retraction} onto $F$ is continuous $r:K\to F$ with $r|_F=\mathrm{id}_F$. Throughout, $e_1,e_2\in H$ are orthonormal and $J\in\Lskew(H)$ is $Jv=\ip{e_1}{v}e_2-\ip{e_2}{v}e_1$ ($\nrm{J}=1,Je_1=e_2$). Figure~\ref{fig:dichotomy} maps the finite-dimensional dichotomy.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.54\textwidth]{figures/topological_dichotomy.png}
  \caption{Finite-dimensional $\np(C(K,H))$ ($\dim H\ge 2,|K|\ge 2$). \textup{(a)} $\cc$ (Theorem~\ref{thm:ext-disc}) and $1/2$ (Theorems~\ref{thm:retraction}, \ref{thm:witness-cubes}, \ref{thm:bd-witness}). \textup{(b)} Comparison with $\np(C(K,H)^*)=\cc$ (Theorem~\ref{thm:dual}, uncountable $\kappa$, $L$ of Theorem~\ref{thm:bd-witness}).}\label{fig:dichotomy}
\end{figure}

\begin{theorem}\label{thm:retraction}
Let $K$ be nonempty compact Hausdorff, $H$ finite-dimensional real Hilbert ($\dim H\ge 2$), and $F\subseteq K$ closed with $K\setminus F$ not $C^*$-embedded in $K$. Suppose either: \textup{(1)} continuous $r:K\to K$ satisfies $r(K)\subseteq F,r|_F=\mathrm{id}_F$; or \textup{(2)} $E\in\Lop(C(K,H))$ obeys $\nrm{E}\le 1$, $(Ex)|_F=x|_F$, and $Ex=\mathbf{1}_v$ whenever $x|_F\equiv v\in H$. Then some $T\in\Lop(C(K,H))$ has $v(T)=1$, $\qn{T}{C(K,H)}=2$, and $\np(C(K,H))=1/2$.
\end{theorem}

\begin{proof}
(1)$\Rightarrow$(2) via $(Ex)(t)=x(r(t))$, so assume~(2). For $U=K\setminus F$ and non-extendable $b\in C_b(U,\R)$, $m(s)=\sup_{N\ni s}\inf_{N\cap U}b\le\inf_{N\ni s}\sup_{N\cap U}b=M(s)$ on $\overline{U}$ separate at some $t^*\in\overline{U}\setminus U\subseteq F$ (else Tietze extends $m$). Clamping $a=\max(-1,\min(1,(2b-M(t^*)-m(t^*))/(M(t^*)-m(t^*))))$ in $[-1,1]$ nears $\pm 1$ around $t^*$. Set $(Tx)(t)=a(t)J(x(t)-(Ex)(t))$ on $U$ ($0$ on $F$). As $\nrm{(Tx)(t)}\le\nrm{x(t)-(Ex)(t)}\to 0$ at $F$, $Tx\in C(K,H)$ and $\nrm{T}\le 2$. On $B$, $\ip{x}{Jx}=0$ gives $|\ip{x(t)}{(Tx)(t)}|\le 1$, so $v(T)\le 1$ (Lemma~\ref{lem:small-s}). For $M_L\in Z$, $\lambda(t)=\ip{e_2}{L(t)e_1}$ is continuous. For $t\in U$, Urysohn $\rho_t$ ($\rho_t(t)=1,\rho_t|_F=0$) gives $x_t=(2\rho_t-1)e_1\in S$ with $Ex_t=\mathbf{1}_{-e_1}$ and $((T-M_L)x_t)(t)=2a(t)e_2-L(t)e_1$, so $\nrm{T-M_L}\ge|2a(t)-\lambda(t)|$. For $\varepsilon>0$, take open $N\ni t^*$ with $|\lambda-\lambda(t^*)|<\varepsilon$ and $t_\pm\in N\cap U$ with $\pm a(t_\pm)>1-\varepsilon$. Then $\nrm{T-M_L}\ge 2+|\lambda(t^*)|-3\varepsilon\to 2+|\lambda(t^*)|$. Proposition~\ref{prop:ck-half-proj} and Theorem~\ref{thm:ck-half} finish.
\end{proof}

\begin{corollary}\label{cor:gdelta-half}
If compact Hausdorff $K$ has a non-isolated $G_\delta$ point $t_0$ and $H$ is finite-dimensional real Hilbert ($\dim H\ge 2$), then $K\setminus\{t_0\}$ is not $C^*$-embedded in $K$ and $\np(C(K,H))=1/2$.
\end{corollary}

\begin{proof}
With $p,t_n,r_n=p(t_n)\downarrow 0$ (Lemma~\ref{lem:gdelta-separator}), let $\psi:(0,\infty)\to[-1,1]$ be linear on $[r_{n+1},r_n]$ with $\psi(r_n)=(-1)^n$ ($-1$ on $[r_1,\infty)$). Then $\psi\circ p$ oscillates between $\pm 1$ along $t_n\to t_0$, so $K\setminus\{t_0\}$ is not $C^*$-embedded. Apply Theorem~\ref{thm:retraction} ($F=\{t_0\},r\equiv t_0$).
\end{proof}

A \emph{cozero set} is $\{f\ne 0\}$ for continuous $f:Y\to\R$. Call $Y$ \emph{basically disconnected} if cozero closures are open, and here an \emph{$F$-space} if disjoint cozero sets have disjoint closures (the $F'$-space property, equivalent to $F$-space on compact Hausdorff spaces). Write $\alpha(D)=D\cup\{\infty\}$ for the one-point compactification of discrete $D$, $\omega+1=\alpha(\N)$, and $\beta Y$ for Stone--\v{C}ech compactification.

\begin{theorem}[Non-$G_\delta$ witnesses]\label{thm:witness-cubes}
Let $D$ be uncountable and $H$ finite-dimensional real Hilbert ($\dim H\ge 2$). \textup{(a)} No singleton in $[0,1]^D$ is $G_\delta$, and $\np(C([0,1]^D,H))=1/2$. \textup{(b)} No singleton in $\{0,1\}^D$ is $G_\delta$, and $\np(C(\{0,1\}^D,H))=1/2$. \textup{(c)} For discrete $D$, every $G_\delta$ singleton in $\alpha(D)$ is open, and $\np(C(\alpha(D),H))=1/2$.
\end{theorem}

\begin{proof}
(a,b) Any $G_\delta$ around $x$ in $K=[0,1]^D$ or $\{0,1\}^D$ contains a cylinder fixing countably many coordinates ($>1$ point), so $\{x\}$ is not $G_\delta$. Factor $K=K_1\times K_2$ ($K_1=[0,1]$ or $\{0,1\}^{C_0}$, countably infinite $C_0\subset D$), pick non-isolated $G_\delta$ $p_1\in K_1$, set $F=\{p_1\}\times K_2$, and put $b(k_1,k_2)=b_1(k_1)$ on $K\setminus F$ using Corollary~\ref{cor:gdelta-half}'s non-extendable $b_1\in C_b(K_1\setminus\{p_1\},\R)$. Slicing any extension at fixed $k_2$ extends $b_1$, so $K\setminus F$ is not $C^*$-embedded. Apply Theorem~\ref{thm:retraction} with $r(k_1,k_2)=(p_1,k_2)$. (c) Every $G_\delta$ around $\infty$ omits countably many points of $D$. Set $b(d_n)=(-1)^n$ on distinct $d_n\in D$ ($0$ elsewhere) and $r\equiv\infty$ in Theorem~\ref{thm:retraction}.
\end{proof}

\begin{proposition}\label{prop:beta-n-explicit}
There is a continuous surjection $q:\beta\N\to\omega+1$ with $q(n)=n$ ($n\in\N$) and $q(\beta\N\setminus\N)=\{\infty\}$; for finite-dimensional real Hilbert $H$ ($\dim H\ge 2$), $\np(C(\omega+1,H))=1/2$.
\end{proposition}

\begin{proposition}\label{prop:beta-n-contrast}
For finite-dimensional real Hilbert $H$ ($\dim H\ge 2$), $\beta\N$ surjects continuously onto $\omega+1$, $\np(C(\beta\N,H))=\cc$, and $1/2<\cc$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:beta-n-explicit}--\ref{prop:beta-n-contrast}]
Extend $n\mapsto n$ continuously to $q:\beta\N\to\omega+1$. Compactness and density give surjectivity, and $q(t)=n\in\N$ ($t\notin\N$) makes $q^{-1}(\{n\})\setminus\{n\}$ open off $\N$. Corollary~\ref{cor:gdelta-half} at $\infty$ gives Proposition~\ref{prop:beta-n-explicit}. Corollary~\ref{cor:stone-cech} and $243/343>1/4$ give Proposition~\ref{prop:beta-n-contrast}.
\end{proof}

\begin{lemma}\label{lem:bd-fspace}
Every basically disconnected topological space is an $F$-space.
\end{lemma}

\begin{lemma}\label{lem:fspace-sequence}
A compact Hausdorff $F$-space has no nontrivial convergent sequence.
\end{lemma}

\begin{lemma}\label{lem:fspace-gdelta}
In a compact Hausdorff $F$-space $Y$, every $G_\delta$ singleton $\{t_0\}$ is open.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:bd-fspace}--\ref{lem:fspace-gdelta}]
For Lemma~\ref{lem:bd-fspace}, disjoint cozero $U,V$ satisfy $V\cap\overline{U}=\emptyset$, so open $\overline{U}$ gives $\overline{V}\cap\overline{U}=\emptyset$. For Lemma~\ref{lem:fspace-sequence}, if distinct $t_n\to t_0$ ($t_n\ne t_0$), separate $t_n$ in compact $\{t_0\}\cup\{t_n\}$ by disjoint open $O_n'\ni t_n$ with Urysohn $\varphi_n$ ($\varphi_n(t_n)=1$). Then $g_0=\sum 2^{-k}\varphi_{2k}$ and $g_1=\sum 2^{-k}\varphi_{2k-1}$ give disjoint cozero $\{g_i>0\}$ with $t_0$ in both closures. Lemmas~\ref{lem:gdelta-separator} and~\ref{lem:fspace-sequence} give Lemma~\ref{lem:fspace-gdelta}.
\end{proof}

\begin{theorem}[A basically disconnected witness]\label{thm:bd-witness}
Let $D$ be uncountable, $p\notin D$, and $L=D\cup\{p\}$ with $U\subseteq L$ open if and only if $p\notin U$ or $L\setminus U$ is countable. For finite-dimensional real Hilbert $H$ ($\dim H\ge 2$): \textup{(a)} $\beta L$ is basically disconnected; \textup{(b)} $\beta L$ is an $F$-space; \textup{(c)} every $G_\delta$ singleton in $\beta L$ is open; \textup{(d)} $\beta L\setminus\{p\}$ is not $C^*$-embedded in $\beta L$; \textup{(e)} $\np(C(\beta L,H))=1/2$.
\end{theorem}

\begin{proof}
Points of $D$ and open sets around $p$ are clopen, so $L$ is Tychonoff and dense in $\beta L$. Continuous $f:L\to\R$ are those with $\{d\in D:f(d)\ne f(p)\}$ countable, identifying $C(\beta L,H)\cong C_b(L,H)$ ($\hat g$ extends $g\in C_b(L,\R)$). For $\chi_E\in C_b(L,\R)$, $W_E=\{\widehat{\chi_E}=1\}=\overline{E}$ is clopen. For $f\in C(\beta L,[0,1])$, $\{f>0\}\cap L$ is countable ($f(p)=0$) or co-countable ($f(p)>0$), so $\overline{\{f>0\}}=W_{\{f>0\}\cap L}$ is open, giving~(a) and~(b)--(c) (Lemmas~\ref{lem:bd-fspace}--\ref{lem:fspace-gdelta}). Split $D=A\sqcup B$ (uncountable), set $\sigma=\pm 1$ on $A,B$ and $g_C=\sigma\chi_C$ (countable $C\subseteq D$), so $\widehat{g_{C_1}}=\widehat{g_{C_2}}$ on $W_{C_1}\cap W_{C_2}=\overline{C_1\cap C_2}$. Each $t\in\beta L\setminus\{p\}$ has Urysohn $f_t$ ($f_t(p)=0,f_t(t)=1$) with countable $C_t=\{f_t|_D\ne 0\}$ and $t\in W_{C_t}$, so $b(t)=\widehat{g_{C_t}}(t)$ extends $\sigma$ to $C_b(\beta L\setminus\{p\},[-1,1])$ and oscillates near $p$, giving~(d)--(e) (Theorem~\ref{thm:retraction}, $r\equiv p$).
\end{proof}

On $C_b(L,H)$, $(Tx)(d)=\sigma(d)J(x(d)-x(p))$ ($d\in D$) and $(Tx)(p)=0$, so $\np=\cc$ fails on basically disconnected $K$. Whether $\np(C(\beta\N\setminus\N,H))$ or any compact $K$ lies in $(1/2,\cc)$ is open.

\section{Bochner \texorpdfstring{$L_1$}{L1} Spaces and the Dual of \texorpdfstring{$C(K,H)$}{C(K,H)}}\label{sec:l1}

Here $(\Omega,\Sigma,\mu)$ is any positive measure space (not assumed $\sigma$-finite), $L_1(E,\mu,H)$ is functions vanishing off $E$, $\operatorname{Part}(B)$ is finite measurable partitions of finite-measure $B$ under refinement ($\pi\vee\pi'$), and $L_1(\mu)_+=\{f\in L_1(\mu,\R):f\ge 0\text{ a.e.}\}$.

\begin{lemma}[Kantorovich modulus]\label{lem:kantorovich}
If $\mu(\Omega)<\infty$ and $T\in\Lop(L_1(\mu,\R))$, then $T=T^+-T^-$ for positive $T^\pm\in\Lop(L_1(\mu,\R))$.
\end{lemma}

\begin{proof}
For $f\in L_1(\mu)_+$, $\mathcal{S}(f)=\{\sum|Tf_k|:f_k\ge 0,\sum f_k=f\}$ is upward directed (via $f_kg_j/f$ on $\{f>0\}$) with $\int g\le\nrm{T}\nrm{f}_1$. Take increasing $\tilde g_n\in\mathcal{S}(f)$ with $\int\tilde g_n\to I(f)=\sup_{\mathcal{S}(f)}\int g$ and set $|T|(f)=\lim\tilde g_n$ (Monotone Convergence). Any $h\in\mathcal{S}(f)$ has $w_n\in\mathcal{S}(f)$ above $\max(h,\tilde g_n)$, so $I(f)\ge\int\max(h,\tilde g_n)\to\int\max(h,|T|(f))\ge I(f)$, forcing $h\le|T|(f)$ a.e. Hence $|Tf|\le|T|(f)$, $\nrm{|T|(f)}_1\le\nrm{T}\nrm{f}_1$, and splitting via $f/(f+g),g/(f+g)$ gives additivity. Extend linearly and put $T^\pm=\tfrac{1}{2}(|T|\pm T)$.
\end{proof}

\begin{lemma}[Partition compressions]\label{lem:partition}
If $\mu(\Omega)<\infty$ and $V\in\Lop(L_1(\mu,\R))$ is positive, put $D_\pi(V)f=\sum_{E\in\pi}\chi_E V(\chi_E f)$ ($\pi\in\operatorname{Part}(\Omega)$). Then some $m_V\in L_\infty(\mu,\R)$ ($0\le m_V\le\nrm{V}$ a.e.) satisfies $\lim_\pi\nrm{D_\pi(V)f-m_V f}_1=0$ on $L_1(\mu,\R)$.
\end{lemma}

\begin{proof}
For $f\ge 0$ and $\pi'$ refining $\pi$, $0\le D_{\pi'}(V)f\le D_\pi(V)f$ a.e. Take refining $\pi_n$ with $\int D_{\pi_n}(V)f\to I(f)=\inf_\pi\int D_\pi(V)f$ and $g=\lim D_{\pi_n}(V)f$ (Dominated Convergence). Any $\pi$ obeys $I(f)\le\int\min(D_\pi(V)f,D_{\pi_n}(V)f)\to\int\min(D_\pi(V)f,g)\le I(f)$ via $\pi\vee\pi_n$, forcing $g\le D_\pi(V)f$ a.e.\ and $\nrm{D_\pi(V)f-g}_1=\int D_\pi(V)f-I(f)\to 0$. Linear $M_Vf=\lim_\pi D_\pi(V)f$ ($\nrm{M_V}\le\nrm{V}$) commutes with $\chi_A$ (refining $\{A,\Omega\setminus A\}$). Setting $m_V=M_V(\chi_\Omega)$ gives $M_V(\chi_A)=\chi_A m_V$, $\int_A m_V\le\nrm{V}\mu(A)$ ($0\le m_V\le\nrm{V}$ a.e.), and $M_Vf=m_V f$ by simple-function density.
\end{proof}

A family $\mathcal{F}\subseteq\Sigma$ is \emph{essentially disjoint} if $0<\mu(B)<\infty$ ($B\in\mathcal{F}$) and $\mu(A\cap B)=0$ ($A\ne B$), and \emph{maximal} if $\mu(S)=0$ whenever $\mu(S)<\infty$ and $\mu(S\cap B)=0$ for all $B\in\mathcal{F}$. Relative to $\mathcal{F}$, $S\in\Lop(L_1(\mu,H))$ is a \emph{local skew multiplier} if some $C\ge 0$ and $W_B:\Omega\to\Lskew(H)$ ($B\in\mathcal{F}$) have $\nrm{W_B(t)}\le C$ for all $B,t$, $t\mapsto W_B(t)y$ a.e.\ strongly measurable for $\mu|_B$ ($B\in\mathcal{F},y\in H$), $S(\chi_B f)=\chi_B Sf$, and $\chi_B(Sf)=\chi_B W_B f$ a.e.\ for all $B,f$.

\begin{theorem}\label{thm:l1-proj}
For positive $(\Omega,\Sigma,\mu)$ and separable real Hilbert $H$ ($\dim H\ge 2$), there are a maximal essentially disjoint $\mathcal{F}\subseteq\Sigma$ and bounded linear $P:\Lop(L_1(\mu,H))\to\Lop(L_1(\mu,H))$ such that for all $U\in\Lop(L_1(\mu,H))$: \textup{(i)} $\nrm{P(U)}\le\nrm{U}$; \textup{(ii)} $P(U)$ is a local skew multiplier relative to $\mathcal{F}$; \textup{(iii)} $v(P(U))=0$ and $P(P(U))=P(U)$; \textup{(iv)} $\nrm{U-P(U)}\le\cc^{-1}v(U)$. Moreover, $v(S)=0$ if and only if $S$ is a local skew multiplier relative to $\mathcal{F}$.
\end{theorem}

\begin{proposition}\label{prop:l1-upper}
If $\dim L_1(\mu,\R)\ge 2$ and $H$ is real Hilbert ($\dim H\ge 2$), then $\np(L_1(\mu,H))\le\cc$.
\end{proposition}

\begin{proposition}\label{prop:l1-rank-one}
If $\dim L_1(\mu,\R)=1$ and $H$ is nonzero real Hilbert, then $\np(L_1(\mu,H))=1$.
\end{proposition}

\begin{theorem}\label{thm:l1}
If $\dim L_1(\mu,\R)\ge 2$ and $H$ is separable real Hilbert ($\dim H\ge 2$), then $\np(L_1(\mu,H))=\cc$.
\end{theorem}

When $L_1(\mu,\R)\ne\{0\}$, fix maximal essentially disjoint $\mathcal{F}=\{B_\alpha:\alpha\in\Gamma\}$ (Lemma~\ref{lem:l1-decomp}(a)). A \emph{bounded skew field} $W=(W_\alpha:B_\alpha\to\Lskew(H))$ has a.e.\ strongly measurable $t\mapsto W_\alpha(t)y$ on $B_\alpha$, $\nrm{W}_\infty=\sup_{\alpha,t}\nrm{W_\alpha(t)}<\infty$, and $M_Wf=\sum_\alpha W_\alpha(\chi_{B_\alpha}f)$.

\begin{lemma}\label{lem:l1-decomp}
For $L_1(\mu,\R)\ne\{0\}$ and real Hilbert $H$, \textup{(a)} a maximal essentially disjoint family exists and every such family is nonempty, and \textup{(b)} for any such $\{B_\alpha\}$, every $f\in L_1(\mu,H)$ has only countably many nonzero $\chi_{B_\alpha}f$, vanishes a.e.\ off their union, and $f\mapsto(\chi_{B_\alpha}f)_\alpha$ is an isometric isomorphism onto $[\bigoplus_\alpha L_1(B_\alpha,\mu,H)]_{\ell_1}$.
\end{lemma}

\begin{proof}
(a) Zorn's lemma under inclusion gives a maximal family. Any nonzero $g\in L_1(\mu,\R)$ has $0<\mu(\{|g|\ge 1/n\})<\infty$ for some $n\ge 1$, so $\emptyset$ is not maximal. (b) Each $\{\nrm{f}\ge 1/n\}$ has finite measure, meeting countably many $B_\alpha$ in positive measure. Maximality makes the complement null, and Dominated Convergence gives the forward isometry. Conversely, summable $(f_\alpha)$ has countable support, its absolutely convergent sum lies in $L_1(\mu,H)$, and essential disjointness gives $\chi_{B_\beta}\sum_\alpha f_\alpha=f_\beta$, proving surjectivity.
\end{proof}

\begin{lemma}\label{lem:l1-multiplier}
For $L_1(\mu,\R)\ne\{0\}$ and real Hilbert $H$: \textup{(a)} every bounded skew field $W$ gives $M_W\in\Lop(L_1(\mu,H))$ with $\nrm{M_W}\le\nrm{W}_\infty$ and $v(M_W)=0$; \textup{(b)} $S$ is a local skew multiplier relative to $\mathcal{F}$ if and only if $S=M_W$ for some bounded skew field $W$.
\end{lemma}

\begin{proof}
(a) Simple-function limits give measurability and $\nrm{M_W}\le\nrm{W}_\infty$ (Lemma~\ref{lem:l1-decomp}(b)). Skewness gives $\nrm{I\pm sM_W}\le\sqrt{1+\nrm{W}_\infty^2 s^2}$ and $v(M_W)=0$ (Lemma~\ref{lem:small-s}). (b) Zero extension and restriction of $W_{B_\alpha}$ to $B_\alpha$ with $f=\sum_\alpha\chi_{B_\alpha}f$.
\end{proof}

\begin{lemma}[Localization inequality]\label{lem:l1-state}
For real Hilbert $H$, $U\in\Lop(L_1(\mu,H))$, $E\in\Sigma$ with $0<\mu(E)<\infty$ and $y\in S_H$, $\mu(E)^{-1}|\int_E\ip{y}{U(\chi_E y)}\,d\mu|+\mu(E)^{-1}\int_{\Omega\setminus E}\nrm{U(\chi_E y)}\,d\mu\le v(U)$.
\end{lemma}

\begin{proof}
Set $f=\mu(E)^{-1}\chi_E y$, $g=Uf$, $\sigma\in\{\pm 1\}$ with $\sigma\int_E\ip{y}{g}\,d\mu\ge 0$, $h=y$ on $E$, $\sigma g/\nrm{g}$ on $\{g\ne 0\}\setminus E$, and $0$ elsewhere. Then $(f,\int\ip{h}{\cdot}\,d\mu)\in\Pi(L_1(\mu,H))$ and $\sigma\int\ip{h}{g}\,d\mu=|\int_E\ip{y}{g}\,d\mu|+\int_{\Omega\setminus E}\nrm{g}\,d\mu\le v(U)$.
\end{proof}

\begin{lemma}\label{lem:l1-extend}
If $L_1(\mu,\R)\ne\{0\}$, $V\in\Lop(L_1(\mu,H))$, $\lambda\ge 0$, $\mathcal{D}\subseteq H$ is dense, and $\nrm{V(\chi_A y)}_1\le\lambda\nrm{y}\mu(A)$ for all $\alpha$, measurable $A\subseteq B_\alpha$, $y\in\mathcal{D}$, then $\nrm{V}\le\lambda$.
\end{lemma}

\begin{proof}
Continuity gives all $y\in H$. Disjointifying over $B_{\alpha_n}$ (Lemma~\ref{lem:l1-decomp}(b)) extends to finite-measure $E$, simple functions, and $L_1$.
\end{proof}

\begin{lemma}[Finite-dimensional $H$]\label{lem:l1-finite}
Let $L_1(\mu,\R)\ne\{0\}$, $H$ real Hilbert ($2\le d=\dim H<\infty$), $U\in\Lop(L_1(\mu,H))$, $U_\alpha f=\chi_{B_\alpha}U(\chi_{B_\alpha}f)$, and $D_\pi(U_\alpha)f=\sum_{E\in\pi}\chi_E U(\chi_E f)$ ($\pi\in\operatorname{Part}(B_\alpha)$). \textup{(a)} Unique $G_\alpha\in L_\infty(B_\alpha,\mu,\Lop(H))$ satisfies $\lim_\pi\nrm{D_\pi(U_\alpha)f-M_{G_\alpha}f}_1=0$ on $L_1(B_\alpha,\mu,H)$, with representative $\nrm{G_\alpha(t)}\le\nrm{U}$ everywhere. \textup{(b)} $W=(\operatorname{skew}G_\alpha)$ is a bounded skew field ($\nrm{W}_\infty\le\nrm{U}$, linear in $U$ a.e.) with $\nrm{U-M_W}\le\cc^{-1}v(U)$.
\end{lemma}

\begin{proof}
In an orthonormal basis $e_1,\dots,e_d$, Lemmas~\ref{lem:kantorovich}--\ref{lem:partition} on $U_{\alpha,ij}\phi=\ip{e_i}{\chi_{B_\alpha}U(\phi e_j)}$ give $m_{\alpha,ij}\in L_\infty$ and unique linear $G_\alpha=(m_{\alpha,ij})$. Countable dense $S_H$ testing gives $\nrm{G_\alpha}\le\nrm{U}$ a.e.\ (zero on a null set). Put $W_\alpha=\operatorname{skew}G_\alpha,S_\alpha=\operatorname{sym}G_\alpha,R_\alpha=U_\alpha-M_{G_\alpha}$. Fix measurable $A\subseteq B_\alpha$ ($\mu(A)>0$). For $f\in L_1(A,\mu,H)$ and $\eta>0$, (a) gives $\pi^*\in\operatorname{Part}(B_\alpha)$ with $\nrm{D_\sigma(U_\alpha)f-M_{G_\alpha}f}_1<\eta$ for every $\sigma$ refining $\pi^*$. Let $\pi^*_A$ be the nonempty $E\cap A$ ($E\in\pi^*$). Completing any $\pi\in\operatorname{Part}(A)$ refining $\pi^*_A$ with the nonempty $E\setminus A$ ($E\in\pi^*$) gives $\sigma\in\operatorname{Part}(B_\alpha)$ refining $\pi^*$ whose complementary pieces contribute zero (as $f$ vanishes off $A$). Since $M_{G_\alpha}$ commutes with indicators, $\nrm{\sum_{E\in\pi}\chi_E R_\alpha(\chi_E f)}_1<\eta$. Fix $y_0\in S_H,\varepsilon>0$. Cover the $\nrm{U}$-ball of $\Lop(H)$ by finitely many $\varepsilon$-balls around $Y_i$ for $\pi_0\in\operatorname{Part}(A)$ with $\nrm{G_\alpha-Y_i}<\varepsilon$ per cell, and apply the subset bound to $\chi_A e_j$ ($\eta=\varepsilon\mu(A)/d$) for $\pi_j\in\operatorname{Part}(A)$. On positive cells $E_k$ of $\pi=\pi_0\vee\pi_1\vee\dots\vee\pi_d$ with center $N_k$ ($S_k=\operatorname{sym}N_k$) and $\delta_k=\mu(E_k)^{-1}\sum_j\nrm{\chi_{E_k}R_\alpha(\chi_{E_k}e_j)}_1$, $\sum\mu(E_k)\delta_k<\varepsilon\mu(A)$ and $\nrm{\chi_{E_k}R_\alpha(\chi_{E_k}y)}_1\le\mu(E_k)\delta_k$ ($S_H$). By Hahn--Banach, $q_k(y)=\mu(E_k)^{-1}\nrm{\chi_{\Omega\setminus E_k}U(\chi_{E_k}y)}_1=\sup_{\nrm{\Lambda}\le 1}\mu(E_k)^{-1}\Lambda(\chi_{\Omega\setminus E_k}U(\chi_{E_k}y))$, so Lemmas~\ref{lem:l1-state}, \ref{lem:hilbert-row} give $\nrm{S_k y_0}+q_k(y_0)\le\cc^{-1}(v(U)+\varepsilon+\delta_k)$. With $\nrm{\chi_{E_k}(U-M_W)(\chi_{E_k}y_0)}_1\le\mu(E_k)(\nrm{S_k y_0}+\varepsilon+\delta_k)$ and off-$E_k$ mass $\mu(E_k)q_k(y_0)$, summing gives $\nrm{(U-M_W)(\chi_A y_0)}_1\le\mu(A)(\cc^{-1}v(U)+2(\cc^{-1}+1)\varepsilon)$. Let $\varepsilon\to 0$ and apply Lemma~\ref{lem:l1-extend}.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.54\textwidth]{figures/planar_and_breach_curves.png}
  \caption{Extremal profiles. \textup{(a)} Lemma~\ref{lem:scalar}'s $G(r)^{-1/2}$ minimizes at $\cc=9\sqrt{21}/49$ ($r=1/3$), below $\sqrt{3}/2$~\cite{klmm2016}. \textup{(b)} Remark~\ref{rem:breach-sensitivity}'s $q(\cos\theta,\sin\theta)^{-1}$ breaches $1/2$, with witness $(24,-7)/25$ giving $25/\sqrt{2762}<\val{breach_dec_4}$.}\label{fig:curves}
\end{figure}

\begin{lemma}[Separable $H$]\label{lem:l1-separable}
If $L_1(\mu,\R)\ne\{0\}$ and $H$ is separable infinite-dimensional real Hilbert, every $U\in\Lop(L_1(\mu,H))$ admits a bounded skew field $W$ (linear in $U$ a.e.) with $\nrm{W}_\infty\le\nrm{U}$ and $\nrm{U-M_W}\le\cc^{-1}v(U)$.
\end{lemma}

\begin{proof}
Fix a complete orthonormal basis $(e_i)_{i\ge 1}$, $H_n=\operatorname{span}\{e_1,\dots,e_n\}$, projection $Q_n$, and $U_n=Q_nU|_{L_1(\mu,H_n)}$ ($n\ge 2$). State pullback gives $v(U_n)\le v(U)$. Lemma~\ref{lem:l1-finite}(a) gives $G^{(n)}_\alpha$ with $Q_nG^{(n+1)}_\alpha|_{H_n}=G^{(n)}_\alpha$ a.e. On each $B_\alpha$, zero $G^{(n)}_\alpha$ on the countable null union where $\nrm{G^{(n)}_\alpha}>\nrm{U}$ or compatibility fails. For $t\in B_\alpha$ and $y\in H_m$, $\ip{e_i}{G^{(n)}_\alpha(t)y}$ stabilizes ($n\ge\max(m,i)$) with squared norms $\le\nrm{U}^2\nrm{y}^2$, giving $G_\alpha(t)\in\Lop(H)$ ($\nrm{G_\alpha(t)}\le\nrm{U}$, linear in $U$ up to null sets, strongly measurable $t\mapsto G_\alpha(t)y$). The same on $(G^{(n)}_\alpha)^*$ gives strong measurability of $G_\alpha(t)^*y$ and $W_\alpha=\operatorname{skew}G_\alpha$ with $Q_nW_\alpha|_{H_n}=W^{(n)}_\alpha$. For $y\in H_{n_0},n\ge\max(n_0,2)$, $\nrm{Q_n(U-M_W)(\chi_A y)}_1=\nrm{(U_n-M_{W^{(n)}})(\chi_A y)}_1\le\cc^{-1}v(U)\nrm{y}\mu(A)$. Monotone Convergence and Lemma~\ref{lem:l1-extend} ($\mathcal{D}=\bigcup H_n$) finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:l1-proj}]
If $L_1(\mu,\R)=\{0\}$, take $\mathcal{F}=\emptyset,P=0$ (Remark~\ref{rem:normed}). Else put $P(U)=M_{W(U)}$ via Lemmas~\ref{lem:l1-decomp}(a), \ref{lem:l1-finite}, \ref{lem:l1-separable}, \ref{lem:l1-multiplier}. Clause~(iv) forces $v(S)=0\Rightarrow S=P(S)$, giving~(iii) and the $Z$-characterization.
\end{proof}

\begin{corollary}\label{cor:l1-lie}
For $L_1(\mu,\R)\ne\{0\}$, separable real Hilbert $H$ ($\dim H\ge 2$), and any maximal essentially disjoint $\mathcal{F}$: \textup{(a)} $Z(L_1(\mu,H))=\{M_W:W\text{ bounded skew field on }\mathcal{F}\}$, and each $S\in Z(L_1(\mu,H))$ admits a representative $W$ with $M_W=S$ and $\nrm{W}_\infty\le\nrm{S}$; \textup{(b)} if $\dim H<\infty$ and $\mu$ is $\sigma$-finite, $Z(L_1(\mu,H))=\{M_W:W\in L_\infty(\mu,\Lskew(H))\}$.
\end{corollary}

\begin{proof}
(a) Theorem~\ref{thm:l1-proj}'s projection on any fixed $\mathcal{F}$ produces $W(S)$ with $M_{W(S)}=S$ and $\nrm{W(S)}_\infty\le\nrm{S}$. (b) Under $\sigma$-finiteness, $\mathcal{F}$ is countable and covers $\Omega$ a.e.\ (Lemma~\ref{lem:l1-decomp}(b)).
\end{proof}

\begin{lemma}\label{lem:l1-hilbert}
For every nonzero real Hilbert space $H$, $\np(H)=1$.
\end{lemma}

\begin{proof}
See Proposition~\ref{prop:singleton}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:l1-rank-one}]
Write $L_1(\mu,\R)=\R\chi_B$ ($0<\mu(B)<\infty$). Finite-measure sets meet $B$ in $0$ or $\mu(B)$ and are null off $B$, so $y\mapsto\mu(B)^{-1}\chi_B y$ maps $H$ isometrically onto $L_1(\mu,H)$. Apply Lemmas~\ref{lem:basic}(c), \ref{lem:l1-hilbert}.
\end{proof}

\begin{lemma}[Two-set witness]\label{lem:l1-witness}
If $\dim L_1(\mu,\R)\ge 2$ and $H$ is real Hilbert ($\dim H\ge 2$), disjoint $E_1,E_2\in\Sigma$ ($0<\mu(E_i)<\infty$) exist; with orthonormal $e_1,e_2$ and $A$ (Lemma~\ref{lem:witness}), $(T'f)(t)=\chi_{E_1}(t)Af(t)+\chi_{E_2}(t)\frac{8}{\mu(E_2)}(\int_{E_1}\ip{f}{e_2}\,d\mu)e_1$ has $v(T')\le 9$ and $\qn{T'}{L_1(\mu,H)}\ge 7\sqrt{7/3}$.
\end{lemma}

\begin{proof}
Simple-function density with $\dim L_1(\mu,\R)\ge 2$ gives two linearly independent finite-measure indicators $\chi_A,\chi_B$, so two of $A\setminus B,B\setminus A,A\cap B$ have positive measure, yielding disjoint $E_1,E_2$. Lemma~\ref{lem:witness}(a,e) and $\sqrt{1+\tau}\le 1+\tau/2$ give $\nrm{x+\sigma sAx}+8s|\ip{x}{e_2}|\le\nrm{x}(1+9s+\tfrac{49}{2}s^2)$, so $v(T')\le 9$ (Lemma~\ref{lem:small-s}). For $S\in Z$, Lemma~\ref{lem:l1-state} on $E_1$ gives $\bar L\in\Lskew(H)$ via $\bar Ly=\mu(E_1)^{-1}\int_{E_1}S(\chi_{E_1}y)\,d\mu$ and $S(\chi_{E_1}y)=0$ a.e.\ off $E_1$. Testing $\mu(E_1)^{-1}\chi_{E_1}u$ yields $\nrm{T'-S}\ge\nrm{(A-\bar L)u}+8|\ip{u}{e_2}|$ ($u\in S_H$). Taking $\sup_{S_H}$ and Lemma~\ref{lem:witness}(c) give $\nrm{T'-S}\ge 7\sqrt{7/3}$.
\end{proof}

\begin{proof}[Proof of Prop.~\ref{prop:l1-upper} and Thm.~\ref{thm:l1}]
Lemmas~\ref{lem:l1-witness}, \ref{lem:basic}(e), \ref{lem:witness}(d) prove Proposition~\ref{prop:l1-upper}. Theorem~\ref{thm:l1-proj} and Lemma~\ref{lem:basic}(d) prove Theorem~\ref{thm:l1}.
\end{proof}

\begin{corollary}\label{cor:complex}
If $\dim L_1(\mu,\R)\ge 2$, then $\np(L_1(\mu,\C)_\R)=\cc=\sqrt{243/343}$.
\end{corollary}

\begin{corollary}\label{cor:complex-examples}
\textup{(a)} For Lebesgue measure on $[0,1]$ or $\R$, $\np(L_1(\mu,\C)_\R)=\cc$. \textup{(b)} If $\dim L_1(\mu,\R)=1$, $\np(L_1(\mu,\C)_\R)=1$.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:complex}--\ref{cor:complex-examples}]
Using $\C_\R\cong\ell_2^2$ (Lemma~\ref{lem:basic}(c)), Theorem~\ref{thm:l1} gives Corollary~\ref{cor:complex}. Two disjoint positive finite-measure sets and Proposition~\ref{prop:l1-rank-one} give Corollary~\ref{cor:complex-examples}.
\end{proof}

With Corollary~\ref{cor:linfty-complex} (where $L_\infty(\mu,\C)_\R\cong C(K_\mu,\ell_2^2)$ improves~\cite{klmm2016}'s $\sqrt{3}/2$ bound to $\cc$), Corollary~\ref{cor:complex} settles Problem~9.6 of~\cite{klmm2016} for complex $L_1$ and $\sigma$-finite $L_\infty$.

For compact Hausdorff $K$ and finite-dimensional real Hilbert $H$ (orthonormal basis $e_1,\dots,e_d$), $M(K,H)$ denotes $d$-tuples $\vec\mu=(\mu_1,\dots,\mu_d)$ of regular signed Borel measures with total-variation norm $|\vec\mu|(K)$.

\begin{lemma}\label{lem:dual-measures}
Let $K$ be compact Hausdorff and $H$ finite-dimensional real Hilbert ($d\ge 1$). \textup{(a)} For finite regular positive Borel $\nu$ and Borel $g\in L_1(\nu,H)$, $\Lambda_{\nu,g}(x)=\int_K\ip{g}{x}\,d\nu$ satisfies $\nrm{\Lambda_{\nu,g}}=\nrm{g}_{L_1(\nu,H)}$. \textup{(b)} Every $\Lambda\in C(K,H)^*$ has a finite regular positive Borel $|\vec\mu|$ and Borel $h:K\to B_H$ ($\nrm{h}=1$ a.e.) with $\Lambda(x)=\int_K\ip{h}{x}\,d|\vec\mu|$ and $\nrm{\Lambda}=|\vec\mu|(K)$. \textup{(c)} $C(K,H)^*\cong M(K,H)$ isometrically.
\end{lemma}

\begin{proof}
Riesz--Markov--Kakutani on $\phi\mapsto\Lambda(\phi e_k)$ gives $\Lambda\leftrightarrow\vec\mu$. For~(a), $\nrm{\Lambda_{\nu,g}}\le\nrm{g}_1$ is clear. Put $h=g/\nrm{g}$ on $\{g\ne 0\}$ ($0$ elsewhere). Absolute continuity and Lusin give compact $F$ with $h|_F$ continuous and $\int_{K\setminus F}\nrm{g}\,d\nu<\varepsilon$. Tietze and $z/\max(1,\nrm{z})$ give $x\in B_{C(K,H)}$ with $x|_F=h|_F$ and $\Lambda_{\nu,g}(x)>\nrm{g}_1-2\varepsilon$. For~(b,c), put $\nu=\sum_k|\mu_k|$, $d\mu_k=g_k\,d\nu$ (Radon--Nikodym), $g=\sum_k g_k e_k$, and $h=g/\nrm{g}$ on $\{g\ne 0\}$ ($0$ elsewhere). For Borel $E\subseteq K$ and finite Borel partition $\{E_j\}$ of $E$, the triangle inequality gives $\sum_j\nrm{\vec\mu(E_j)}=\sum_j\nrm{\int_{E_j}g\,d\nu}\le\int_E\nrm{g}\,d\nu$. For Borel simple $s=\sum_j v_j\chi_{E_j}$ on $E$, $\sum_j\nrm{\vec\mu(E_j)}\ge\int_E\nrm{s}\,d\nu-\int_E\nrm{g-s}\,d\nu$. Approximating $g\chi_E$ in $L_1(\nu,H)$ yields $|\vec\mu|(E)=\int_E\nrm{g}\,d\nu$, so $|\vec\mu|=\nrm{g}\,\nu$ is total variation, regular via absolute continuity and regularity of $\nu$. Thus $\Lambda(x)=\int_K\ip{h}{x}\,d|\vec\mu|$ ($\nrm{h}=1$ a.e.), and~(a) gives $\nrm{\Lambda}=|\vec\mu|(K)$, proving~(b)--(c).
\end{proof}

\begin{proposition}\label{prop:dual-isometry}
If compact Hausdorff $K$ has $|K|\ge 2$ and $H$ is finite-dimensional real Hilbert ($\dim H\ge 2$), some positive $(\Omega,\Sigma,\mu)$ with $\dim L_1(\mu,\R)\ge 2$ admits a surjective linear isometry $C(K,H)^*\to L_1(\mu,H)$.
\end{proposition}

\begin{proof}
Zorn's lemma gives a maximal pairwise singular family $\{\nu_\gamma:\gamma\in\Delta\}$ of regular Borel probabilities on $K$. Finite subfamilies $\nu_{\gamma_1},\dots,\nu_{\gamma_N}$ admit disjoint Borel carriers $D_i$ ($\nu_{\gamma_i}(K\setminus D_i)=0$). Lemma~\ref{lem:dual-measures}(a) on $\nu=\sum_i\nu_{\gamma_i}$ and $\sum_i\chi_{D_i}f_{\gamma_i}$ makes $J((f_\gamma))(x)=\sum_\gamma\int_K\ip{f_\gamma}{x}\,d\nu_\gamma$ isometric on finite supports, hence on $[\bigoplus_\gamma L_1(\nu_\gamma,H)]_{\ell_1}$. For $\Lambda\in C(K,H)^*$ with $(|\vec\mu|,h)$ from Lemma~\ref{lem:dual-measures}(b), Lebesgue decomposition $|\vec\mu|=\rho_\gamma+\rho_\gamma^\perp$ gives $\sum_{i=1}^N\rho_{\gamma_i}\le|\vec\mu|$, leaving countably many $\rho_{\gamma_n}\ne 0$. The positive regular remainder $\eta=|\vec\mu|-\sum\rho_{\gamma_n}\le\rho_\gamma^\perp$ is singular to every $\nu_\gamma$, so $\eta=0$ (else $\eta/\eta(K)$ contradicts maximality). Writing $\rho_{\gamma_n}=\phi_n\nu_{\gamma_n}$ and $f_{\gamma_n}=\phi_n h$ shows $J$ is onto. On $\Omega=K\times\Delta$ with $\Sigma=\{E:E^\gamma\text{ Borel}\}$ and $\mu_{\mathrm{disj}}(E)=\sum_\gamma\nu_\gamma(E^\gamma)$, integrable functions have countably many nonzero sections, giving the $\ell_1$-sum. Urysohn separation of distinct $t_1,t_2\in K$ yields $2d$ independent functionals $x\mapsto\ip{e_k}{x(t_j)}$ in $C(K,H)^*$, and $\dim L_1(\mu_{\mathrm{disj}},\R)\le 1$ forces $\dim L_1(\mu_{\mathrm{disj}},H)\le d$, so $\dim L_1(\mu_{\mathrm{disj}},\R)\ge 2$.
\end{proof}

\begin{theorem}\label{thm:dual}
If compact Hausdorff $K$ has $|K|\ge 2$ and $H$ is finite-dimensional real Hilbert ($\dim H\ge 2$), then $\np(C(K,H)^*)=\cc$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:dual-isometry}, Theorem~\ref{thm:l1}, and Lemma~\ref{lem:basic}(c) give $\np(C(K,H)^*)=\cc$. Conjugating Theorem~\ref{thm:l1-proj}'s $P$ by the isometry $U:C(K,H)^*\to L_1(\mu,H)$ gives a written contractive projection $\widetilde P(T)=U^{-1}P(UTU^{-1})U$ onto $Z(C(K,H)^*)$ with $\nrm{T-\widetilde P(T)}\le\cc^{-1}v(T)$.
\end{proof}

\begin{corollary}\label{cor:dual-measures}
Under Theorem~\ref{thm:dual}'s hypotheses, $\np(M(K,H))=\cc$.
\end{corollary}

\begin{corollary}\label{cor:dual-gap-gdelta}
If compact Hausdorff $K$ has a non-isolated $G_\delta$ point $t_0$ and $H$ is finite-dimensional real Hilbert ($\dim H\ge 2$), then $\np(C(K,H)^*)=\cc$, $\np(C(K,H))=1/2$, and $\np(C(K,H)^*)-\np(C(K,H))>\val{gap_lower_4}$.
\end{corollary}

\begin{corollary}\label{cor:dual-gap-retraction}
Under Theorem~\ref{thm:retraction}'s hypotheses, $\np(C(K,H)^*)=\cc$, $\np(C(K,H))=1/2$, and $\np(C(K,H)^*)-\np(C(K,H))>\val{gap_lower_4}$.
\end{corollary}

\begin{corollary}\label{cor:dual-gap-interval}
For $X=C([0,1],\C)_\R$, $\np(X^*)=\cc$, $\np(X)=1/2$, and $\np(X^*)-\np(X)>\val{gap_lower_4}$.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:dual-measures}--\ref{cor:dual-gap-interval}]
Lemma~\ref{lem:dual-measures}(c) and Theorem~\ref{thm:dual} give Corollary~\ref{cor:dual-measures}. Non-isolation (Corollary~\ref{cor:gdelta-half}) and non-$C^*$-embedding (Theorem~\ref{thm:retraction}) give $|K|\ge 2$ and $\np=1/2$, so Theorem~\ref{thm:dual} and $8416^2\cdot 343<243\cdot 10^8$ give Corollaries~\ref{cor:dual-gap-gdelta}--\ref{cor:dual-gap-retraction}. Pointwise $C([0,1],\C)_\R\cong C([0,1],\ell_2^2)$ and its adjoint give Corollary~\ref{cor:dual-gap-interval} at $t_0=0$.
\end{proof}

Corollary~\ref{cor:dual-gap-gdelta} covers every infinite compact metric space ($[0,1]$, Cantor set), as each has a non-isolated point and metric points are $G_\delta$. Theorems~\ref{thm:witness-cubes}, \ref{thm:bd-witness}, and~\ref{thm:dual} give the same gap for $[0,1]^\kappa,\{0,1\}^\kappa,\alpha(\kappa)$ (uncountable $\kappa$), and $\beta L$. Extremally disconnected $K$ ($|K|\ge 2$) have both indices $\cc$ (Theorems~\ref{thm:ext-disc}, \ref{thm:dual}).

\section{Infinite-Dimensional Fibres}\label{sec:inf}

In infinite-dimensional real inner product $H$ (possibly incomplete), Gram--Schmidt gives orthonormal $(e_n)_{n\ge 0}$. Covering norm-compact $C\subseteq H$ by $\varepsilon/2$-balls and applying Bessel's inequality gives $\sup_C|\ip{e_n}{w}|\to 0$. Hence for compact $K$, strongly continuous $L:K\to\Lop(H)$, $y\in H$, and $x\in C(K,H)$, $\sup_K|\ip{e_n}{L(t)y}|\to 0$ and $\sup_K|\ip{e_n}{x(t)}|\to 0$.

\begin{theorem}[Upper bound $1/2$]\label{thm:inf-upper}
If $K$ is infinite compact Hausdorff and $H$ is infinite-dimensional real inner product (possibly incomplete), some $T\in\Lop(C(K,H))$ has $v(T)=1/2$, $\qn{T}{C(K,H)}=1$, $\nrm{T}=1$, and $\np(C(K,H))\le 1/2$.
\end{theorem}

\begin{proof}
Pick non-isolated $p\in K$ and separate $t_n\ne p$ from $p$ by disjoint open $U_n\ni t_n$ with Urysohn $\varphi_n$ ($\varphi_n(t_n)=1$, supported in $U_n$). Put $u=\sum_{n\ge 1}\varphi_n e_n$ ($\nrm{u}\le 1,u\perp e_0$) and $(Tx)(t)=\ip{u(t)}{x(t)}e_0$. Disjoint $\{\varphi_n>0\}$ and $\sup_K|\ip{e_n}{x(t)}|\to 0$ make the series converge uniformly, so $Tx\in C(K,H)$ and $\nrm{T}\le 1$. On $B_{C(K,H)}$ with $y=x(t)$, either $u(t)=0$ or one $n$ has $\varphi_n(t)>0$, giving $|\ip{y}{(Tx)(t)}|=\varphi_n(t)|\ip{e_n}{y}\ip{e_0}{y}|\le\tfrac{1}{2}(\ip{e_n}{y}^2+\ip{e_0}{y}^2)\le 1/2$, so $v(T)\le 1/2$ (Lemma~\ref{lem:small-s}). Testing $\mathbf{1}_{(e_0+e_1)/\sqrt{2}}$ at $t_1$ gives $v(T)=1/2$. For $M_L\in Z$, $(T-M_L)\mathbf{1}_{e_n}$ at $t_n$ against $e_0$ gives $\nrm{T-M_L}\ge|1+\ip{e_n}{L(t_n)e_0}|\to 1$, so $\qn{T}{C(K,H)}=\nrm{T}=1$.
\end{proof}

\begin{corollary}\label{cor:beta-gap}
For infinite $\Gamma$ and infinite-dimensional real Hilbert $H$, $\np(C(\beta\Gamma,H))\le 1/2<\cc=\np(\ell_\infty(\Gamma,H))$.
\end{corollary}

\begin{proof}
Theorems~\ref{thm:inf-upper} and~\ref{thm:ellinf}(iii) with $\cc^2=243/343>1/4$.
\end{proof}

\begin{theorem}[Strict breach of $1/2$]\label{thm:breach}
If compact Hausdorff $K$ has a non-isolated $G_\delta$ point $t_0$ and $H$ is infinite-dimensional real inner product (possibly incomplete), some $T\in\Lop(C(K,H))$ has $v(T)=1$ and $\qn{T}{C(K,H)}\ge\sqrt{2762}/25$, so $\np(C(K,H))\le 25/\sqrt{2762}<\val{breach_dec_4}<1/2$.
\end{theorem}

\begin{proof}
With $p,t_n\to t_0,r_n=p(t_n)\downarrow 0$ (Lemma~\ref{lem:gdelta-separator}), set $m_0=2r_1,m_n=(r_n+r_{n+1})/2$, linear tents $\psi_n$ on $[m_n,m_{n-1}]$ ($\psi_n(r_n)=1$, $0$ off it), $\varphi_n=\psi_n\circ p$ (disjoint $\{\varphi_n>0\}$, $\varphi_n(t_n)=1,\varphi_n(t_0)=0$), $u=\sum\varphi_n e_n$ ($\nrm{u}\le 1$), and $(Tx)(t)=(-\tfrac{1}{2}\ip{e_0}{x(t)}+\ip{u(t)}{x(t)})e_0-\ip{e_0}{x(t)-x(t_0)}u(t)$. Off $t_0$ ($p>0$), neighborhoods meet at most two $\operatorname{supp}\varphi_n$, making $Tx$ locally a finite continuous sum. Uniform convergence of $\sum\varphi_n(t)\ip{e_n}{x(t)}$ (by disjoint $\{\varphi_n>0\}$ and $\sup_K|\ip{e_n}{x(t)}|\to 0$) and $\nrm{\ip{e_0}{x(t)-x(t_0)}u(t)}\le\nrm{x(t)-x(t_0)}\to 0$ at $t_0$ give $Tx\in C(K,H)$ and $\nrm{(Tx)(t)}^2\le\tfrac{25}{4}$ on $B$. With $x_0=\ip{e_0}{x(t)},x_u=\ip{u(t)}{x(t)},y_0=\ip{e_0}{x(t_0)}$ ($x_0^2+x_u^2\le 1,|y_0|\le 1$), $\ip{x(t)}{(Tx)(t)}=-\tfrac{1}{2}x_0^2+x_uy_0\in[-1,1]$ ($\ge\tfrac{1}{2}(1-|x_u|)^2-1$), giving $v(T)\le 1$ (Lemma~\ref{lem:small-s}). Testing $\varphi_1\mathbf{1}_{e_1}+(1-\varphi_1)\mathbf{1}_{e_0}$ at $t_1$ gives $v(T)=1$. For $M_L\in Z$, $(\alpha,\beta)=(\tfrac{24}{25},-\tfrac{7}{25})$ and $x^{(n)}=\varphi_n\mathbf{1}_{\alpha e_0+\beta e_n}+(1-\varphi_n)\mathbf{1}_{-e_0}$ give $(Tx^{(n)})(t_n)=-\tfrac{19}{25}e_0-\tfrac{49}{25}e_n$ and $\varepsilon_n=\ip{e_n}{L(t_n)e_0}\to 0$, so $\nrm{T-M_L}^2\ge(\tfrac{19}{25}-\beta\varepsilon_n)^2+(\tfrac{49}{25}+\alpha\varepsilon_n)^2\to\tfrac{2762}{625}$.
\end{proof}

\begin{remark}[Unit-circle sensitivity]\label{rem:breach-sensitivity}
Unit $(\alpha,\beta)$ gives $q(\alpha,\beta)^2=(-\tfrac{1}{2}\alpha+\beta)^2+(\alpha+1)^2=2+2\alpha+\tfrac{1}{4}\alpha^2-\alpha\beta$ and $\np(C(K,H))\le q(\alpha,\beta)^{-1}$ (\texttt{compute.py}). Here \texttt{cl07\_\allowbreak{}strict\_\allowbreak{}breach} uses $(\tfrac{24}{25},-\tfrac{7}{25})$, giving $25/\sqrt{2762}<\val{breach_dec_4}$ with no optimality claim (Figure~\ref{fig:curves}).
\end{remark}

\begin{theorem}[Positivity on $c(\ell_2)$]\label{thm:positivity}
For $c(\ell_2)=C(\omega+1,\ell_2)$ and $b=1/(\cc^{-1}+\sqrt{2}(\cc^{-1}+1))$, $\val{pos_dec_4}<b\le\np(C(\omega+1,\ell_2))$.
\end{theorem}

\begin{proof}
Set $K=\omega+1,H=\ell_2$ (standard orthonormal basis $(g_i)$), $T\in\Lop(C(K,H)),V=v(T)$, $P_k$ the orthogonal projection onto $\operatorname{span}\{g_1,\dots,g_k\}$ ($P_0=0$), $Q_k=I-P_k$, $\varepsilon>0$. At $n\in\N$, $C(K,H)\cong H\oplus_\infty Y_n$ ($Y_n=\{x(n)=0\}$), $A_ny=(T(\chi_{\{n\}}y))(n)=S_ny+W_ny$ ($W_n=\operatorname{skew}A_n$), and Lemma~\ref{lem:rows}(a) give $\nrm{(Tx)(n)-W_nx(n)}\le\cc^{-1}V\nrm{x}$. Testing $\mathbf{1}_y$ gives $\nrm{E_n}\le\cc^{-1}V$ ($E_n:=C(n)-W_n$). At $\infty$, $\nrm{\operatorname{sym}C(\infty)}\le V$, so $\Delta_n:=W_n-D(\infty)=(C(n)-C(\infty))-E_n+\operatorname{sym}C(\infty)$. Strong continuity gives $N_1<N_2<\cdots$ with $\nrm{(C(n)-C(\infty))P_k}<\varepsilon$ ($n\ge N_k$). Put $k_n=\max\{k:N_k\le n\}$ ($0$ if $n<N_1$), so $k_n\to\infty$ and $\nrm{\Delta_n P_{k_n}}<\varepsilon+(\cc^{-1}+1)V=:M$. Let $L(\infty)=D(\infty)$ and $L(n)=D(\infty)+Q_{k_n}\Delta_n Q_{k_n}\in\Lskew(H)$. Boundedness and $Q_{k_n}y\to 0$ give $M_L\in Z$ (Proposition~\ref{prop:lie-ck}). At $n$, $W_n-L(n)=\Delta_n P_{k_n}+P_{k_n}\Delta_n Q_{k_n}$ ($\nrm{P_{k_n}\Delta_n}=\nrm{\Delta_n P_{k_n}}<M$) gives $\nrm{(W_n-L(n))y}\le\sqrt{2}M$ ($B_H$), hence $\nrm{(Tx)(n)-L(n)x(n)}\le b^{-1}V+\sqrt{2}\varepsilon$ ($B$). Proposition~\ref{prop:pointwise} gives $\le 2V\le b^{-1}V$ at $\infty$, so $\nrm{T-M_L}\le b^{-1}V+\sqrt{2}\varepsilon$. Let $\varepsilon\to 0$ ($\val{pos_dec_4}<b$).
\end{proof}

\begin{remark}[Separable transfer]\label{rem:pos-separable}
Theorems~\ref{thm:breach} and~\ref{thm:positivity} give $\val{pos_dec_4}<\np(c(\ell_2))\le 25/\sqrt{2762}<\val{breach_dec_4}$, transferring via $H\cong\ell_2$ (Lemma~\ref{lem:basic}(c)) to every separable infinite-dimensional real Hilbert $H$ (written, with \texttt{cl07\_\allowbreak{}c\_\allowbreak{}l2\_\allowbreak{}positivity} on $\ell_2$).
\end{remark}

\section{Formalization Scope, Prior Work, and Open Problems}\label{sec:scope}\label{sec:lean}

\textbf{Lean conventions.} Sections~\ref{sec:seq}--\ref{sec:inf} cover $32$ Lean~4~\cite{demoura2021} + Mathlib~\cite{mathlib2020} compared declarations ($14$ theorems, $7$ propositions, $9$ corollaries, $2$ lemmas, $25$ main and $7$ additional in Section~\ref{sec:trust-boundary}, and metadata groups singleton, finite-$K$, Stone--\v{C}ech, $\beta\N$ contrast, and rank-one as main for $30$ main plus two $F$-space lemmas). Other items are written (Lemmas~\ref{lem:state}, \ref{lem:l1-state}, \ref{lem:l1-hilbert}, Proposition~\ref{prop:pointwise} also appear internally). Guards use rank or nontriviality, Proposition~\ref{prop:lie-ck} and Theorems~\ref{thm:inf-upper}, \ref{thm:breach} omit completeness, and existential witnesses stay in proofs. Both \texttt{cl05\_\allowbreak{}dual\_\allowbreak{}CKH\_\allowbreak{}isometry} and \texttt{cl05\_\allowbreak{}dual\_\allowbreak{}CKH\_\allowbreak{}exact\_\allowbreak{}index} formalize \texttt{StrongDual} via $L_1(\mu,H)$, leaving $M(K,H)$ and Section~\ref{sec:l1}'s contractive dual projection by conjugation written. Also \texttt{cl07\_\allowbreak{}c\_\allowbreak{}l2\_\allowbreak{}positivity} uses $\ell_2$, and $\val{gap_lower_4},\val{breach_dec_4},\val{pos_dec_4}$ are rational bounds.

\textbf{Prior work and numbering.} Citations to~\cite{klmm2016} use the 22~July 2017 revision (arXiv~v1 shifts sections by $+1$ to Proposition~7.5, Problems~10.4, 10.6, Example~5.8, journal unread). Classical-index stability is~\cite{martinpaya2000} (Proposition~1, Theorems~5, 8) and complex $C(K,E)$ Hermitian multipliers~\cite[Theorem~4]{flemingjamison1980}. Unrefereed~\cite{hughes2026hilbertsum,hughes2026ck} supply the planar bound, $\ell_2^d$ groundwork, written $Z(C(K,H))$, and a Section~7 remark conditional on~\cite{hughes2026hilbertsum} Lemma~20 giving $\np=\cc$ for $\ell_1(\Gamma,\ell_2^d)$ ($|\Gamma|\ge 2$), $C(K,\ell_2^d)^*$ (countably infinite $K$), $C(K,\ell_2^d)$ (finite $|K|\ge 3$), and $c_0(\ell_2^d)$. On complex $L_1$ (finite measure, separable Hilbert), \cite[Theorem~(3.25), p.~133]{flemingjamison1977} characterizes Hermitian operators as bounded weakly measurable self-adjoint multipliers (unused in our real proof). Rosenthal (Lie algebras) is unused (snippets only).

\textbf{Scope, open problems and searches.} Our $\cc$ theorems assume separable $H$ for $L_1(\mu,H)$ and $\dim H<\infty$ for $\sigma$-finite $L_\infty(\mu,H)$, extremally disconnected $C(K,H)$, and $C(K,H)^*$ ($|K|\ge 2$). Complex results cover Problem~9.6 only on $L_1,L_\infty,C([0,1])$. For nonseparable $H$ with $\dim L_1(\mu,\R)\ge 2$, Proposition~\ref{prop:l1-upper} proves only $\np(L_1(\mu,H))\le\cc$, and exact nonseparable $L_1$ and infinite-dimensional $L_\infty,C(K,H)^*$ lie outside scope. Three questions stay open, namely \textup{(i)} whether any compact $K$ (notably $\beta\N\setminus\N$) gives $\np(C(K,H))\in(1/2,\cc)$ ($2\le\dim H<\infty$), \textup{(ii)} exact $\np(c(\ell_2))\in(\val{pos_dec_4},\val{breach_dec_4})$, and \textup{(iii)} whether $\np(C(K,H))>0$ for all infinite $K$, $\dim H=\infty$ (e.g.\ $[0,1],\beta\N$). Beyond credited sources, main values and bounds were not found in logged searches (arXiv, Google Scholar, CORE, zbMATH Open, OEIS, Hexagon, DataCite Zenodo, public GitHub, earlier Semantic Scholar check of~\cite{klmm2016}). Rate limits hit final-day Semantic Scholar and OpenAlex/OSF, one zbMATH query failed, and print books, paywalled texts, and the journal edition of~\cite{klmm2016} are unsearched (archive log).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces} ($194$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $25$ of $25$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $32$ of $66$ ($48\%$) separately compared in pure-kernel Lean~4; $34$ written outside the comparison (some may also have internal deposited Lean proofs).
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 32/32 exact (automated check only). Witness module (Sanity.lean via SecondNumericalIndexHilbertFunctionSpaces/receipt.json): 30 of 30 hypothesis-satisfiability checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($16$ definitions ($14$ core + $2$ supporting), $32$ theorem signatures), $30$ of $30$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/second-numerical-index-hilbert-function-spaces}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:basic}: Basic facts & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:small-s}: Small-$s$ criterion & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:scalar}: Scalar inequality & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:planar}: Planar inequality & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:hilbert-row}: Hilbert row & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:rows}: Rows and columns & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:witness}: Plane witness & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:seq-explicit}: Sequence-space projection & Written & No separate compared declaration; see the text \\
Theorem~\ref{thm:c0}: The space $c_0(\Gamma,H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}c0} \\
Theorem~\ref{thm:ellinf}: The space $\ell_\infty(\Gamma,H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}ell\allowbreak{}Inf} \\
Theorem~\ref{thm:ell1}: The space $\ell_1(\Gamma,H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}ell1} \\
Proposition~\ref{prop:singleton}: One coordinate & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}singleton} \\
Corollary~\ref{cor:finite-K}: Finite $K$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}finite\_\allowbreak{}K} \\
Corollary~\ref{cor:stone-cech}: Stone--\v{C}ech compactifications & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl01\_\allowbreak{}stone\allowbreak{}Cech} \\
Lemma~\ref{lem:state}: States at a point & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:two-plane}: Two-plane lemma & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:pointwise}: Pointwise estimate & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:lie-ck}: Skew multipliers on $C(K,H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl06\_\allowbreak{}lie\_\allowbreak{}algebra} \\
Proposition~\ref{prop:ck-half-proj}: Finite-dimensional projection & Written & No separate compared declaration; see the text \\
Theorem~\ref{thm:ck-half}: Lower bound $1/2$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}ge\_\allowbreak{}half} \\
Lemma~\ref{lem:gdelta-separator}: $G_\delta$ separator & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:ck-upper}: Universal upper bound & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl02\_\allowbreak{}universal\_\allowbreak{}upper} \\
Theorem~\ref{thm:ext-disc}: Extremally disconnected spaces & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl02\_\allowbreak{}extremally\_\allowbreak{}disconnected} \\
Lemma~\ref{lem:dedekind}: Order completeness of $C(K)$ for extremally disconnected $K$ & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:regular}: Regularity of operators on $C(K)$ for extremally disconnected $K$ & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:comeager}: Atomic part on a comeager set & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:atomic}: Atomic estimate & Written & No separate compared declaration; see the text \\
Corollary~\ref{cor:linfty}: $L_\infty$ of a $\sigma$-finite measure & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl02\_\allowbreak{}Linfty\_\allowbreak{}sigma\allowbreak{}Finite} \\
Corollary~\ref{cor:linfty-complex}: Complex $L_\infty$ as a real space & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl02\_\allowbreak{}complex\_\allowbreak{}Linfty} \\
Theorem~\ref{thm:retraction}: Retraction criterion for the value one half & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl03\_\allowbreak{}retraction\_\allowbreak{}criterion} \\
Corollary~\ref{cor:gdelta-half}: Non-isolated $G_\delta$ points & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}non\allowbreak{}Isolated\_\allowbreak{}g\allowbreak{}Delta\_\allowbreak{}gives\_\allowbreak{}half} \\
Theorem~\ref{thm:witness-cubes}: Non-$G_\delta$ witnesses & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl03\_\allowbreak{}zfc\_\allowbreak{}witnesses\_\allowbreak{}cubes\_\allowbreak{}one\allowbreak{}Point} \\
Proposition~\ref{prop:beta-n-explicit}: The value $1/2$ for $\omega + 1$ & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:beta-n-contrast}: Surjection $\beta\mathbb{N} \to \omega + 1$ and $n^\prime(C(\beta\mathbb{N}, H)) = c > 1/2$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl03\_\allowbreak{}stone\allowbreak{}Cech\_\allowbreak{}nat\_\allowbreak{}contrast} \\
Lemma~\ref{lem:bd-fspace}: Basically disconnected spaces are $F$-spaces & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}is\allowbreak{}FSpace\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Basically\allowbreak{}Disconnected} \\
Lemma~\ref{lem:fspace-sequence}: Compact Hausdorff $F$-spaces have no nontrivial convergent sequences & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:fspace-gdelta}: $G_\delta$ points of compact $F$-spaces & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}is\allowbreak{}FSpace\_\allowbreak{}no\_\allowbreak{}non\allowbreak{}Isolated\_\allowbreak{}g\allowbreak{}Delta} \\
Theorem~\ref{thm:bd-witness}: A basically disconnected witness & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl03\_\allowbreak{}basically\_\allowbreak{}disconnected\_\allowbreak{}witness} \\
Lemma~\ref{lem:kantorovich}: Kantorovich modulus & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:partition}: Partition compressions & Written & No separate compared declaration; see the text \\
Theorem~\ref{thm:l1-proj}: Projection and residual for Bochner $L_1$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl04\_\allowbreak{}L1\_\allowbreak{}projection\_\allowbreak{}and\_\allowbreak{}residual} \\
Proposition~\ref{prop:l1-upper}: Upper bound for Bochner $L_1$ of rank at least two & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl04\_\allowbreak{}L1\_\allowbreak{}upper\_\allowbreak{}bound} \\
Proposition~\ref{prop:l1-rank-one}: One-dimensional $L_1(\mu)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl04\_\allowbreak{}L1\_\allowbreak{}rank\_\allowbreak{}one} \\
Theorem~\ref{thm:l1}: Index of $L_1(\mu, H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl04\_\allowbreak{}L1\_\allowbreak{}exact\_\allowbreak{}index} \\
Lemma~\ref{lem:l1-decomp}: Decomposition along a maximal family & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-multiplier}: Bounded skew fields & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-state}: Localization inequality & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-extend}: Norm from indicator functions & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-finite}: Finite-dimensional $H$ & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-separable}: Separable $H$ & Written & No separate compared declaration; see the text \\
Corollary~\ref{cor:l1-lie}: Operators of numerical radius zero on $L_1(\mu, H)$ & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-hilbert}: Hilbert spaces & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:l1-witness}: Two-set witness & Written & No separate compared declaration; see the text \\
Corollary~\ref{cor:complex}: Complex $L_1$ as a real space & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl04\_\allowbreak{}complex\_\allowbreak{}L1} \\
Corollary~\ref{cor:complex-examples}: Complex $L_1$ examples & Written & No separate compared declaration; see the text \\
Lemma~\ref{lem:dual-measures}: Vector measures representing the dual & Written & No separate compared declaration; see the text \\
Proposition~\ref{prop:dual-isometry}: The dual of $C(K, H)$ as an $L_1$ space & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl05\_\allowbreak{}dual\_\allowbreak{}CKH\_\allowbreak{}isometry} \\
Theorem~\ref{thm:dual}: Index of the dual of $C(K, H)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl05\_\allowbreak{}dual\_\allowbreak{}CKH\_\allowbreak{}exact\_\allowbreak{}index} \\
Corollary~\ref{cor:dual-measures}: Index of $M(K, H)$ & Written & No separate compared declaration; see the text \\
Corollary~\ref{cor:dual-gap-gdelta}: Dual gap at a non-isolated $G_\delta$ point & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl05\_\allowbreak{}strict\_\allowbreak{}dual\_\allowbreak{}separation\_\allowbreak{}g\allowbreak{}Delta} \\
Corollary~\ref{cor:dual-gap-retraction}: Dual gap under the retraction criterion & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl05\_\allowbreak{}strict\_\allowbreak{}dual\_\allowbreak{}separation\_\allowbreak{}retraction} \\
Corollary~\ref{cor:dual-gap-interval}: Dual gap for $C([0,1], \mathbb{C})$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl05\_\allowbreak{}unit\_\allowbreak{}interval\_\allowbreak{}complex\_\allowbreak{}separation} \\
Theorem~\ref{thm:inf-upper}: Upper bound $1/2$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl06\_\allowbreak{}infinite\_\allowbreak{}dim\_\allowbreak{}upper\_\allowbreak{}half} \\
Corollary~\ref{cor:beta-gap}: Gap between $C(\beta\Gamma, H)$ and $\ell_\infty(\Gamma, H)$ & Written & No separate compared declaration; see the text \\
Theorem~\ref{thm:breach}: Strict breach of $1/2$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl07\_\allowbreak{}strict\_\allowbreak{}breach} \\*
Theorem~\ref{thm:positivity}: Positivity on $c(\ell_2)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}Hilbert\allowbreak{}Function\allowbreak{}Spaces.\allowbreak{}cl07\_\allowbreak{}c\_\allowbreak{}l2\_\allowbreak{}positivity} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section*{Data Availability and Use of AI}

The Lean~4 (\texttt{v4.35.0} + Mathlib) development comprises $12$ library modules, \texttt{Challenge.lean} (holding $32$ Palomar Comparator specification placeholders) and \texttt{Solution.lean}, proving all $32$ compared declarations ($14$ theorems, $7$ propositions, $9$ corollaries, $2$ lemmas) with zero \texttt{sorry} in \texttt{Solution.lean} and the proved library modules, zero \texttt{native\_\allowbreak{}decide}, $194$ axiom queries reporting only \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}, and $60$ sanity theorems ($30$ satisfiability witnesses and $30$ definition/mutant checks). Exact rational \texttt{compute.py} runs \val{exact_checks} checks and rejects \val{mutants_caught} planted mutants. All sources, scripts, figures and logs are archived at \url{https://mathdiscoveries.org/results/second-numerical-index-hilbert-function-spaces}. All results, proofs and formalizations were generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}